\documentclass{amsart}

\usepackage{amssymb, amsmath, amsthm}
\usepackage{mathrsfs}
\IfFileExists{mathabx.sty}{\usepackage{mathabx}}{}
\usepackage{xcolor}
\usepackage{verbatim}
\usepackage[shortlabels]{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[fleqn,tbtags]{mathtools}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Weighted Calderón formulas and domains of functions of sectorial operators},
            pdfauthor={Jan van Neerven}}

\address{Delft Institute of Applied Mathematics\\
Delft University of Technology\\
P.O. Box 5031\\
2600 GA Delft\\
The Netherlands}
\email{J.M.A.M.vanNeerven@tudelft.nl}

\let\le\leqslant
\let\ge\geqslant

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Ran}{\operatorname{\mathsf{R}}}

\newcommand{\Dom}{\operatorname{{D}}}

\newcommand{\dd}{\,{\rm d}}

\newcommand{\n}{\|}
\newcommand{\calL}{\mathscr L}

\newcommand{\D}{\mathsf{D}}
\newcommand{\ii}{i}
\newcommand{\e}{\mathrm e}
\newcommand{\dt}{\,\frac{\mathrm dt}{t}}

\newcommand{\HS}{H^\infty}
\newcommand{\Spsi}{\mathcal S_\psi}

\title[Weighted Calder\'on formulas]{Weighted Calder\'on formulas and domains of functions of sectorial operators}

\author{Jan van Neerven}

\date{\today}

\begin{document}

\begin{abstract}
Let $A$ be an injective sectorial operator of angle $\omega(A)$ with dense domain and dense
range in a complex Banach space $X$. For a bounded measurable
weight $w$ and a kernel $\psi\in H^1(\Sigma_\theta)$, where
$\omega(A)<\theta<\pi$, define $m\in H^\infty(\Sigma_\theta)$ by
$$m(z)=\int_0^\infty w(t)\psi(tz)\dt.$$
We prove that if $z\mapsto \log(z)\psi(z)$ belongs to $H^1(\Sigma_\theta)$,
then an element $x\in X$ belongs to $\D(m(A))$ if and only if the weighted Calder\'on integrals $$\int_a^b w(t)\psi(tA)x\dt$$
converge as $a\downarrow 0$ and $b\to \infty$, and that in this case we have
\[
 m(A)x=\int_0^\infty w(t)\psi(tA)x\dt.
\]
Here, $m(A)$ is the (possibly unbounded) closed operator defined through the extended Dunford calculus. An example on $X = c_0$ shows that this conclusion can fail
even when the kernel satisfies the logarithmic moment condition of every
order $0<\alpha<1$. For each prescribed order $0<\alpha<1$ we also give an example on a
Hilbert space.

In the converse direction, for each $\omega(A)<\sigma\le\pi$ we give a kernel
$\psi_\sigma$, depending only on $\sigma$, such that every $F\in H^\infty(\Sigma_\sigma)$ admits a weight $w_F$ representing $F$.
The weight is an angular average arising from an inversion formula for a
generalised Stieltjes transform.

Finally, we show that a weak estimate for the representing kernel
gives a bounded holomorphic calculus on the prescribed sector and
an explicit bound for the imaginary powers of $A$.

Along the way we obtain improvements of \cite[Propositions 10.2.5 and 10.2.11]{HNVW2}.
\end{abstract}

\date{\today}



\maketitle

\section{Introduction}\label{sec:introduction}\label{setup}

Let $A$ be a sectorial operator of angle $\omega(A)$ acting in a Banach space $X$, with domain $\D(A)$ and range $\Ran(A)$, and let $\psi\in H^1(\Sigma_\theta)$, where $\omega(A)<\theta<\pi$ and
$\Sigma_\theta = \{z\in \C\setminus\{0\}:\, |\arg(z)|< \theta\}$ (for the definition of this space see Section \ref{subsec:preliminaries}).
The Calder\'on reproducing formula (see, e.g., \cite[Proposition~10.2.5]{HNVW2}) asserts that if $\int_0^\infty\psi(t)\,\mathrm dt/t=1$, then
\begin{equation}\label{Calderon} \int_0^\infty \psi(tA)x\dt =x \qquad (x\in\D(A)\cap\Ran(A))
\end{equation}
with convergence in the improper sense.
The same proposition gives convergence to $x$ for every
$x\in\overline{\D(A)\cap\Ran(A)}$ under the logarithmic moment condition
\begin{equation}\label{intro:logmom}
  \big[z\mapsto(\log z)\psi(z)\big]\in H^1(\Sigma_\theta).
\end{equation}
When $A$ has dense domain and dense range, this closure is all of $X$.

In this paper we study the weighted improper integrals
\begin{equation}\label{eq:wx}
  \int_0^\infty w(t)\psi(tA)x\,\frac{\mathrm dt}{t},
\end{equation}
where $w$ is bounded and measurable. The associated scalar symbol
\begin{equation}\label{scalar}
  m(z)=\int_0^\infty w(t)\psi(tz)\,\frac{\mathrm dt}{t}
  \qquad (z\in\Sigma_\theta)
\end{equation}
belongs to $H^\infty(\Sigma_\theta)$. Weighted integrals of this form
occur in the work of Cowling, Doust, McIntosh and Yagi. In their proof
of \cite[Theorem~4.4, in particular (4.3)]{CDMY}, they represent
the restrictions of bounded holomorphic symbols to a smaller
sector by weighted integrals of dilates of $\psi$. A weak estimate on
$\psi(tA)$ then gives a bounded holomorphic calculus. In the proof of
\cite[Theorem~5.1]{CDMY}, they take the
character weight $w(t)=t^{-is}$. For this weight, the resulting symbol is a scalar
multiple of $z^{is}$, and the same weak estimate, together with a
lower bound on the Mellin coefficient, gives an exponential bound
on the imaginary powers.

Our first main result, Theorem \ref{thm:main1}, concerns convergence for an individual vector
$x\in X$, without assuming a weak estimate on $\psi(tA)$. Suppose
that $A$ is injective with dense domain and dense range, and let $m(A)$
be defined by the extended Dunford calculus, that is,
\begin{align*}
 \D(m(A))&:=\{x\in X:\,(\eta m)(A)x\in\Ran(\eta(A))\}
\\ m(A)&:=(\eta(A))^{-1}(\eta m)(A),
 \end{align*}
where $\eta(z)=z/(1+z)^2$; the inverse $(\eta(A))^{-1}$ has domain $\Ran(\eta(A))$.
Under the logarithmic moment condition \eqref{intro:logmom} on $\psi$, we prove that the weighted improper integral \eqref{eq:wx}
converges if and only if $x\in\D(m(A))$, in which case its value is
$m(A)x$:
$$ m(A)x = \lim_{\substack {a\downarrow 0 \\ b\to\infty}} \int_{a}^{b} w(t)\psi(tA)x\dt =: \int_0^\infty w(t)\psi(tA)x\dt.$$
In fact, weak convergence along one prescribed sequence of intervals
$(a_n,b_n)$ with $a_n\downarrow 0$ and $b_n\to\infty$ suffices to identify
the domain.

The logarithmic moment in \eqref{intro:logmom} is sharp.
Theorem~\ref{bad} gives a single normalised kernel $\psi\in H^1(\Sigma_\theta)$
satisfying
\[
 \sup_{|\sigma|<\theta}\int_0^\infty
 (1+|\log r|)^\alpha |\psi(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r}
 <\infty\qquad(0<\alpha<1)
\]
such that, for a suitable fixed character weight $w$, the symbol $\Spsi w$ vanishes
identically, yet for a sectorial operator $A$ on $c_0$ the truncated integrals
$\int_{2^{-N}}^{2^N} w(t)\psi(tA)x\dt$ are unbounded as $N\to\infty$ for certain vectors $x\in c_0$. For each
prescribed $0<\alpha<1$, Theorem~\ref{thm:hilbert-logmoment} gives
the same phenomenon on a Hilbert space, with the operator and the
kernel now allowed to depend on $\alpha$.

For the unweighted case, Theorem~\ref{allrepro} will prove that
\[
 \sup_{0<a<b<\infty}\Bigl\|\int_a^b\psi(tA)\dt\Bigr\|
 \le C_{A,\theta}\|\psi\|_{H^1(\Sigma_\theta)}.
\]
By density, the normalised reproducing formula \eqref{Calderon}
therefore extends to every $x\in X$ without the logarithmic moment
condition \eqref{intro:logmom}. The uniform bound also follows from
the Hardy--Sobolev calculus of Batty, Gomilko and Tomilov
\cite[Theorem~8.6]{BGTHardy}. In Section~\ref{reproduction} we give
a direct contour proof.

Section~\ref{sec:powers} considers the weights $t^\beta$ associated with
fractional powers. For a character weight, the conclusion depends on
one Mellin coefficient.
Let $\psi\in H^1(\Sigma_\theta)$, and suppose that $s\in\R$ is such that $c_\psi(-s):=\int_0^\infty t^{-is}\psi(t)\dt\ne0$. For such $s$, the logarithmic moment condition \eqref{intro:logmom} can again be omitted.
For every prescribed sequence $0<a_n<b_n$ with $a_n\to0$ and
$b_n\to\infty$, Theorem~\ref{powers} gives
\[
  x\in\D(A^{is})
  \quad\Longleftrightarrow\quad
  \lim_{n\to\infty}\int_{a_n}^{b_n}
       t^{-is}\psi(tA)x\,\frac{\mathrm dt}{t}
  \ \ \text{exists in}\ X,
\]
and in this case we have
\[
  A^{is}x
  =\frac{1}{c_\psi(-s)}\int_0^\infty t^{-is}\psi(tA)x\,\frac{\mathrm dt}{t}.
\]

Corollary~\ref{bip:one} gives a corresponding test for boundedness of
this individual power. The resolvent and semigroup formulas for
fractional powers follow from the same argument.

In Section \ref{sec:prescribed} we consider the converse question of representing a prescribed
symbol. For each angle $\omega(A)<\sigma\le\pi$, Theorem~\ref{thm:main2} gives an explicit
kernel $\psi_\sigma$, depending only on $\sigma$, such that every
$F\in H^\infty(\Sigma_\sigma)$ admits a weight $w_F$ satisfying
$\|w_F\|_\infty\le\|F\|_{H^\infty(\Sigma_\sigma)}$ and
\begin{equation}\label{angular-representation}
  F(A)x=\int_0^\infty w_F(t)\psi_\sigma(tA)x\,\frac{\mathrm dt}{t}
  \qquad (x\in\D(F(A))).
\end{equation}
This kernel satisfies the logarithmic moment
condition \eqref{intro:logmom} on every sector $\Sigma_\theta$ with
$0<\theta<\sigma$. Here again convergence of the improper integral characterises the
domain of the operator. The weight $w_F(t)$ is the angular average of $F$ on the arc of radius
$t^{-1}$ in the given sector. After a power substitution this is the
order-two inversion formula of Schwarz \cite[(16)]{Schwarz}.

Corollary~\ref{cor:prescribed-tests} characterises boundedness of the
calculus on $\Sigma_\sigma$ by testing the weights $w_F$ in
\eqref{angular-representation}. Testing all weights in the unit ball
of $L^\infty(0,\infty)$ gives the optimal constant $C_{\psi_\sigma}(A)$
in the weak estimate \eqref{weakconstant}.
When this constant is finite, the bound on
$w_F$ gives
\[
  \|F(A)\|\le C_{\psi_\sigma}(A)\|F\|_{\infty,\Sigma_\sigma}
  \qquad(F\in H^\infty(\Sigma_\sigma)).
\]

In Section~\ref{squares} we apply the weak estimate to character
weights at all frequencies. Theorem~\ref{bip:angle} gives the bound
\[
  \|A^{\ii s}\|\le C_{\psi_\sigma}(A)
       \frac{\sinh(\sigma s)}{\sigma s}\qquad(s\in\R),
\]
where the quotient has value one at zero. In particular,
$\omega_{\mathrm{BIP}}(A)<\sigma$. On a Hilbert space,
Corollary~\ref{cor:hilbert-powers} identifies this strict growth
condition with the paired square function estimates \eqref{upper}
for $\rho_\sigma(tA)$ and its adjoint. Here $\rho_\sigma$ is the
holomorphic square root of $\psi_\sigma$ that is positive on
$(0,\infty)$. If the square function constants are $M$ and $M_*$,
one may take $MM_*$ in place of $C_{\psi_\sigma}(A)$ in both displays.

Appendix~\ref{sec:mellin-inversion} compares the weighted
Calder\'on integral with the classical Mellin inversion formula.
For an integrable bounded weight the two representations agree
whenever the imaginary powers have exponential growth of order
strictly less than $\theta$.

Throughout the paper, our standing assumptions are as follows.
In the weighted formula \eqref{eq:wx}, we assume that $\psi\in H^1(\Sigma_\theta)$ and that $w$ is
measurable and essentially bounded, except that in
Section~\ref{sec:powers} we also allow the power weights $w(t)=t^\beta$
specified there. For the reproducing
formula, unless otherwise stated we use the normalisation
\begin{equation}\label{normalisation}
 \int_0^\infty\psi(t)\dt=1.
\end{equation}
An {\em improper integral} always means an independent
two-endpoint limit in the norm of the underlying Banach space. Thus, by definition,
\begin{equation}\label{formal}
\int_0^\infty w(t)\psi(tA)x\dt =  \lim_{\substack {a\downarrow 0 \\ b\to\infty}} \int_{a}^{b} w(t)\psi(tA)x\dt
\end{equation}
whenever the right-hand side limit exists.

\section{Preliminaries}

\subsection{Hardy spaces on sectors}\label{subsec:preliminaries}

For angles
$0<\theta<\pi$ we write $$\Sigma_\theta=\{z\in\C\setminus\{0\}:\,|\arg z|<\theta\},$$
with arguments taken in $(-\pi,\pi)$. We also set
$\Sigma_\pi=\C\setminus(-\infty,0]$.
Using the principal branch of the logarithm, we write
$z^\beta=\exp(\beta\log z)$. Following
\cite[Definition~10.2.1]{HNVW2}, for $1\le p<\infty$ we define $H^p(\Sigma_\theta)$ as the Banach space of holomorphic functions $h:\Sigma_\theta\to \C$ for which the norm
\[
 \|h\|_{H^p(\Sigma_\theta)}
 =\sup_{|\sigma|<\theta}\Bigl(\int_0^\infty|h(r\e^{\ii \sigma})|^p
                         \,\frac{\mathrm dr}{r}\Bigr)^{1/p}
\]
is finite. The space $H^\infty(\Sigma_\theta)$ consists of the
bounded holomorphic functions on $\Sigma_\theta$, with the supremum norm. Dilation $h\mapsto h(t\,\cdot)$, $t>0$, is an isometry in
each of these spaces, by the substitution $s=tr$.

We shall occasionally assume the logarithmic moment condition
\begin{equation}\label{logmom}
 \sup_{|\sigma|<\theta}\int_0^\infty
 (1+|\log r|)|\psi(r\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}<\infty .
\end{equation}
Since $|\log r|\le|\log(re^{\ii \sigma})|
\le|\log r|+\theta$, this is equivalent to requiring that both $z\mapsto\psi(z)$ and $z\mapsto(\log z)\psi(z)$ belong to
$H^1(\Sigma_\theta)$. A bound of the form
\begin{equation}\label{decay}
 |\psi(z)|\le C\min(|z|^s,|z|^{-s})\qquad (s>0)
\end{equation}
implies \eqref{logmom}. Indeed, with $u=\log r$,
\[
 \sup_{|\sigma|<\theta}\int_0^\infty
 (1+|\log r|)|\psi(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r}
 \le C\int_\R(1+|u|)\e^{-s|u|}\dd u
 =2C\bigl(s^{-1}+s^{-2}\bigr).
\]

\begin{lemma}[Interior estimates]\label{interior}
Let $h\in H^1(\Sigma_\theta)$, $g(z):=h(\e^z)$, and
$0<\delta<\theta$. On $\{|\operatorname{Im}z|\le\delta\}$ the function
$g$ is bounded and tends to zero uniformly as
$|\operatorname{Re}z|\to\infty$. Moreover
$u\mapsto\sup_{|\sigma|\le\delta}|g(u+\ii \sigma)|$ is integrable on $\R$.
\end{lemma}
\begin{proof}
Choose $b>0$ with $\delta+b<\theta$. The mean value identity for $g$
on the disc $D$ of radius $b$ centred at $u+\ii \sigma$ gives, for $|\sigma|\le\delta$,
\begin{equation}\label{submean}
 |g(u+\ii \sigma)|\le
 \frac1{\pi b^2}
 \int\!\!\int_{D}|g(s+\ii y)|
 \,\mathrm dy\,\mathrm ds \le
 \frac1{\pi b^2}
 \int_{u-b}^{u+b}\int_{-\delta-b}^{\delta+b}|g(s+\ii y)|
 \,\mathrm dy\,\mathrm ds.
\end{equation}
By the definition of the Hardy norm,
\[
 \int_{-\delta-b}^{\delta+b}\int_\R |g(s+\ii y)|\dd s\dd y
 \le 2(\delta+b)\|h\|_{H^1(\Sigma_\theta)}.
\]
Thus the bound \eqref{submean} is uniform in $u$ and tends to $0$ as
$|u|\to\infty$. On integrating this bound in $u$, each $s$ is
counted over an interval of length $2b$. Fubini's theorem gives
\[
 \int_\R\sup_{|\sigma|\le\delta}|g(u+\ii\sigma)|\dd u
 \le \frac{4(\delta+b)}{\pi b}\|h\|_{H^1(\Sigma_\theta)}.
\]
\end{proof}
In particular, if $h,k\in H^1(\Sigma_\theta)$ and $0<\eta<\theta$,
the interior bound gives
\[
 \|hk\|_{H^1(\Sigma_\eta)}
 \le \|h\|_{H^\infty(\Sigma_\eta)}\|k\|_{H^1(\Sigma_\theta)}<\infty .
\]

\subsection{The sectorial calculus and its regularisation}

Let $X$ be a complex Banach space. Throughout, $A$ is a closed,
densely defined, injective sectorial operator in $X$ with dense range, of angle $0\le \omega(A)<\pi$. Its spectrum is contained in the closed sector of angle $\omega(A)$.
For every $\omega(A)<\delta<\pi$ the sectorial resolvent bound gives
\[
 \sup_{\substack{z\ne0\\|\arg z|\ge\delta}}\|zR(z,A)\|<\infty .
\]
For estimates on the two boundary rays we write
$M_\delta:=\sup_{|\arg z|=\delta}\|zR(z,A)\|$.
For $\omega(A)<\delta<\theta<\pi$ and $h\in H^1(\Sigma_\theta)$, the Dunford integral
\begin{equation}\label{cauchy1}
 h(A)=\frac1{2\pi\ii}\int_{\partial\Sigma_\delta}h(z)R(z,A)\dd z
\end{equation}
is well defined as a Bochner integral in $\calL(X)$ and independent of the choice of $\delta\in (\omega(A),\theta)$,
and it satisfies
\begin{equation}\label{cauchy2}
 \qquad \|h(A)\|\le\frac{M_\delta}{2\pi}\sum_{\sigma=\pm\delta}
          \int_0^\infty |h(r\e^{\ii \sigma})|\,\frac{\mathrm dr}{r} \le \frac{M_\delta}{\pi}\n h\n_{H^1(\Sigma_\theta)},
\end{equation}
where the upper ray is traversed towards zero and the lower ray away from
zero. For $h,k\in H^1(\Sigma_\theta)$ the multiplicative rule for the Dunford calculus reads
\[
 h(A)k(A)=(hk)(A),
\]
see \cite[Theorem~10.2.2]{HNVW2}.
Here the estimate at the end of Section~\ref{subsec:preliminaries} gives
$hk\in H^1(\Sigma_\eta)$ for every $\omega(A)<\eta<\theta$.
We may therefore compute $(hk)(A)$ by \eqref{cauchy1} on any contour
$\partial\Sigma_\delta$ with $\omega(A)<\delta<\eta$.

Our treatment of the extended Dunford calculus and fractional powers follows
\cite[Chapter~15]{HNVW3}; see also \cite[Chapters~1--2]{Haase}.
For bounded holomorphic functions $F$ we always
use the regulariser $$\eta(z)=z/(1+z)^2.$$
The inequality
\begin{equation}\label{geometric}
 |1+z|\ge \cos(\theta/2)(1+|z|)\qquad(z\in\Sigma_\theta)
\end{equation}
which follows by squaring both sides and using
$4|z|\le(1+|z|)^2$, shows that $\eta$
satisfies \eqref{decay} with $s=1$. The bounded operator
$$\eta(A):=A(I+A)^{-2}$$ is injective, and its range, which is dense, is given by
$$\Ran(\eta(A))=\D(A)\cap\Ran(A).$$

If $F\in H^\infty(\Sigma_\theta)$, then $\eta F\in H^1(\Sigma_\theta)$, and the Dunford calculus defines the bounded operator $(\eta F)(A)$. We put
\begin{equation}\label{regular}
 \begin{aligned}
 \D(F(A))&:=\{x\in X:\,(\eta F)(A)x\in\Ran(\eta(A))\}, \\
 F(A)&:=(\eta(A))^{-1}(\eta F)(A).
 \end{aligned}
\end{equation}
The assignment $F \mapsto F(A)$ is called the {\em extended Dunford calculus}.
Since the inverse $(\eta(A))^{-1}$ has domain $\Ran(\eta(A))$, a pair $(x,y)\in X\times X$ belongs to the graph of $F(A)$ precisely when the {\em graph identity}
$$\eta(A)y=(\eta F)(A)x$$ holds. Both operators in this equation are bounded,
so the graph is closed, as in \cite[Proposition~15.1.11]{HNVW3}. As a result, $F(A)$ is a closed operator.
By the multiplicativity of the Dunford calculus,
$(\eta F)(A)\eta(A)=\eta(A)(\eta F)(A)$. The characterisation of the graph just mentioned therefore
gives $\eta(A)x\in\D(F(A))$ and $$F(A)\eta(A)x=(\eta F)(A)x \qquad (x\in X).$$ If $F\in H^1(\Sigma_\theta)\cap H^\infty(\Sigma_\theta)$, the operator defined by the Dunford calculus \eqref{cauchy1} satisfies the same graph equation on $X$ and hence
agrees with \eqref{regular}.

If $F\in H^\infty(\Sigma_\sigma)$ with $\omega(A)<\sigma\le\pi$,
we may apply \eqref{regular} to the restriction of $F$ to any sector
$\Sigma_\theta$ with $\omega(A)<\theta<\sigma$. Indeed, given two
such angles $\theta_1,\theta_2$, we may choose
$\omega(A)<\delta<\min\{\theta_1,\theta_2\}$. Both Dunford integrals
for $(\eta F)(A)$ then have the same integrand on
$\partial\Sigma_\delta$. Thus \eqref{regular} gives the same domain and
the same operator for both choices. In particular, this defines $F(A)$
for every bounded holomorphic function on the slit plane $\C\setminus (-\infty,0]$.

For $\omega(A)<\theta<\pi$, we recall that $A$ has a {\em bounded $H^\infty(\Sigma_\theta)$-calculus} if $F(A)$ is bounded for every $F\in H^1(\Sigma_\theta)\cap H^\infty(\Sigma_\theta)$ and there is a finite constant $K_\theta\ge 0$ such that
\begin{align}\label{eq:Ktheta-Hinfty}\|F(A)\|\le K_\theta\|F\|_\infty, \qquad F\in H^1(\Sigma_\theta)\cap H^\infty(\Sigma_\theta).
\end{align}
Under this assumption, the approximation argument of
\cite[Proposition~10.2.11]{HNVW2} extends the Dunford calculus to a
bounded calculus on $H^\infty(\Sigma_\theta)$.
As explained in \cite[Chapter~15]{HNVW3}, this extension agrees
with the extended Dunford calculus. Indeed, if $T$ is the bounded
operator assigned to $F\in H^\infty(\Sigma_\theta)$ by the former
calculus, its multiplicativity gives
\[
  \eta(A)T=(\eta F)(A).
\]
Since $\eta F\in H^1(\Sigma_\theta)\cap H^\infty(\Sigma_\theta)$,
the right-hand side is given by the Dunford integral.
Thus, for every $x\in X$, the pair $(x,Tx)$ satisfies the graph
equation \eqref{regular}. It follows that $\D(F(A))=X$ and
$F(A)=T$. Moreover, the extension preserves the bound in
\eqref{eq:Ktheta-Hinfty}. More precisely, we have
\[
 \|F(A)\|\le K_\theta\|F\|_{\infty,\Sigma_\theta}
 \qquad (F\in H^\infty(\Sigma_\theta)).
\]

\begin{proof}
The rational approximants used in \cite[proof of Proposition~10.2.11,
$\mathrm{(2)}\Rightarrow\mathrm{(3)}$]{HNVW2} give the extension bound
$K_\theta$ for $\theta\le\pi/2$ and $K_\theta/\sin\theta$ for
$\pi/2<\theta<\pi$.
The following argument gives the bound $K_\theta$ throughout. Fix $F\in H^\infty(\Sigma_\theta)$. For
$n\ge1$ put
\[
 F_n(z)=F(z)\exp\Bigl(-\frac{(\log z)^2+\theta^2}{n}\Bigr)
 \qquad(z\in\Sigma_\theta).
\]
Writing $z=r\e^{\ii\sigma}$, we have
$\operatorname{Re}((\log z)^2)=(\log r)^2-\sigma^2$. Since
$|\sigma|<\theta$, it follows that
\[
 |F_n(r\e^{\ii\sigma})|
 \le \|F\|_\infty\,\exp\Bigl(-\frac{(\log r)^2}{n}\Bigr).
\]
In particular $\|F_n\|_\infty\le\|F\|_\infty$. Integrating on each
ray and substituting $u=\log r$ gives
\[
 \|F_n\|_{H^1(\Sigma_\theta)}
 \le \|F\|_\infty\int_\R \e^{-u^2/n}\dd u
 =\sqrt{\pi n}\,\|F\|_\infty .
\]
Thus $F_n$ belongs to the test class and
$\|F_n(A)\|\le K_\theta\|F\|_\infty$ for every $n$.

For each $z\in\Sigma_\theta$ we have $F_n(z)\to F(z)$. Fix
$\omega(A)<\delta<\theta$. By multiplicativity and \eqref{cauchy2},
\[
 \begin{aligned}
 \|(F_n(A)-F(A))\eta(A)\|
 &=\|[\eta(F_n-F)](A)\|\\
 &\le \frac{M_\delta}{2\pi}\sum_{\sigma=\pm\delta}
        \int_0^\infty
        |\eta(r\e^{\ii\sigma})|\,|(F_n-F)(r\e^{\ii\sigma})|\,
                         \frac{\mathrm dr}{r}
 \to  0 .
 \end{aligned}
\]
Indeed, on each ray the integrand is dominated by
$2\|F\|_\infty|\eta(r\e^{\ii\sigma})|$, which is integrable against
$\mathrm dr/r$. For $u=\eta(A)y$ the contour estimate therefore gives
\[
 \|F_n(A)u-F(A)u\|
 \le \|(F_n(A)-F(A))\eta(A)\|\,\|y\|\to 0.
\]
We apply the test function bound to the vector $u$ itself. Passing
to the limit in that bound gives
\[
 \|F(A)u\|=\lim_{n\to\infty}\|F_n(A)u\|
 \le K_\theta\|F\|_\infty\|u\|
 \qquad(u\in\Dom(A)\cap\Ran(A)).
\]
Now let $x\in X$. Since $\Dom(A)\cap\Ran(A)$ is dense in $X$, we can
choose $u_j\in\Dom(A)\cap\Ran(A)$ with $u_j\to x$. We have already
identified $F(A)$ with the bounded operator $T$, so $F(A)u_j\to F(A)x$.
It follows that
\[
 \|F(A)x\|=\lim_{j\to\infty}\|F(A)u_j\|
 \le K_\theta\|F\|_\infty\lim_{j\to\infty}\|u_j\|
 = K_\theta\|F\|_\infty\|x\|.\qedhere
\]
\end{proof}

At the endpoint $\sigma=\pi$ we use the operators $F(A)$ defined
above by restriction to an interior sector. We say that $A$ has a
bounded $H^\infty(\Sigma_\pi)$-calculus if these operators are
everywhere defined and there is a constant $K_\pi$ such that
\[
 \|F(A)\|\le K_\pi\|F\|_{\infty,\Sigma_\pi}
 \qquad(F\in H^\infty(\Sigma_\pi)).
\]

For a holomorphic function $F$ of at most polynomial growth at the origin
and near infinity, choose an integer $k\ge1$ such that
$\eta^k F\in H^1(\Sigma_\theta)\cap H^\infty(\Sigma_\theta)$,
restricting to an interior sector above $\omega(A)$ if necessary.
Replacing $\eta(A)$ by $\eta(A)^k$ in \eqref{regular} gives the
graph equation $\eta(A)^k y=(\eta^k F)(A)x$. The resulting closed
operator is independent of the choice of exponent $k$
\cite[Proposition~15.1.9]{HNVW3}.

Suppose that $h$ and $Fh$ belong to $H^1(\Sigma_\theta)$. Then
\begin{equation}\label{module}
\begin{aligned}
 F(A)h(A)x&=(Fh)(A)x &&(x\in X),\\
 h(A)F(A)x&=(Fh)(A)x &&(x\in\D(F(A))).
\end{aligned}
\end{equation}
Indeed, multiplicativity of the Dunford calculus gives
\[
  (\eta^k F)(A)h(A)=\eta(A)^k(Fh)(A).
\]
Applied to $x\in X$, this
is the graph equation for the pair $(h(A)x,(Fh)(A)x)$, giving the
first identity. For the second, take $y=F(A)x$. Applying $h(A)$ to
$\eta(A)^k y=(\eta^k F)(A)x$ and commuting the bounded calculus
operators gives
\[
  \eta(A)^k h(A)y=\eta(A)^k(Fh)(A)x .
\]
Injectivity of $\eta(A)^k$ now gives the assertion.

\section{Convergence of weighted integrals}\label{sec:weighted}

We now fix a function $\psi\in H^1(\Sigma_\theta)$ and a bounded measurable function $w: (0,\infty)\to \C$.
For $0<a<b<\infty$ we define
\[
 m_{a,b}(z):=\int_a^b w(t)\psi(tz)\dt,\qquad
 T_{a,b}x:=\int_a^b w(t)\psi(tA)x\dt .
\]
We write $m(z) = (\mathcal S_\psi w)(z)$ for the scalar integral
in \eqref{scalar},
$$ m(z) = (\mathcal S_\psi w)(z) = \int_0^\infty w(t)\psi(tz)\,\frac{\mathrm dt}{t},
  \qquad z\in\Sigma_\theta.
$$
The scalar integral defining $m(z)$ converges absolutely for every $z\in \Sigma_\theta$.
We first identify the limit of $T_{a,b}x$ for those vectors $x\in X$
for which the limit exists as $a\downarrow0$ and $b\to\infty$.

\begin{proposition}\label{basic}
Let $\psi\in H^1(\Sigma_\theta)$ and $m=\Spsi w$. Then
$m\in H^\infty(\Sigma_\theta)$ and
\begin{equation}\label{scalarbound}
  \|m\|_{H^\infty(\Sigma_\theta)}
  \le \|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
\end{equation}
The same bound holds for $m_{a,b}$, which also belongs to
$H^1(\Sigma_\theta)$. Moreover, $T_{a,b}=m_{a,b}(A)$ as operators
in $\calL(X)$, and
\begin{equation}\label{regconv}
  \lim_{\substack{a\downarrow0\\ b\to\infty}}
  \|T_{a,b}\eta(A)-(\eta m)(A)\|=0.
\end{equation}
\end{proposition}

\begin{proof}
For $z=r\e^{\ii \sigma}$, the substitution $s=tr$ gives
\[
  \int_0^\infty |w(t)\psi(tz)|\dt
  \le \|w\|_\infty
      \int_0^\infty|\psi(s\e^{\ii \sigma})|\,\frac{\mathrm ds}{s}
  \le \|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
\]
This proves the bound in \eqref{scalarbound} and, by restricting
the integral to $(a,b)$, the same bound for $m_{a,b}$.

For fixed $0<a<b<\infty$, the function $m_{a,b}$ is holomorphic
by Morera's theorem and Fubini's theorem. Indeed, if $K$ is a compact
subset of $\Sigma_\theta$, then $\psi$ is bounded on the compact set
$\{tz:\,a\le t\le b,\ z\in K\}$. To see that $m$ is holomorphic as
well, choose $0<r_0<R$ and $0<\delta<\theta$ such that
$r_0\le |z|\le R$ and $|\arg z|\le\delta$ for all $z\in K$.
The same substitution $s=t|z|$ gives
\[
 \sup_{z\in K}|m(z)-m_{a,b}(z)|
 \le \|w\|_\infty
 \Bigl(\int_0^{aR}+\int_{br_0}^\infty\Bigr)
       \sup_{|\sigma|\le\delta}|\psi(s\e^{\ii \sigma})|
       \,\frac{\mathrm ds}{s}.
\]
By Lemma~\ref{interior}, the function under these integrals is
integrable with respect to $\mathrm ds/s$. Thus $m_{a,b}\to m$
uniformly on $K$ as $a\downarrow0$ and $b\to\infty$. This proves
that $m$ is holomorphic, and \eqref{scalarbound} now gives
$m\in H^\infty(\Sigma_\theta)$.

Fix $|\sigma|<\theta$.
Using Fubini's theorem, we obtain the bound
\[
 \begin{aligned}
 \int_0^\infty |m_{a,b}(r\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}
 &\le \int_a^b |w(t)|
       \int_0^\infty|\psi(tr\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}\dt
 \le \log(b/a)\|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
 \end{aligned}
\]
Taking the supremum over $\sigma$ gives $m_{a,b}\in H^1(\Sigma_\theta)$.

Fix $\omega(A)<\delta<\theta$. In the contour
integral for $\psi(tA)$ the substitution $\lambda=tz$ gives
$R(tz,tA)=t^{-1}R(z,A)$ and $\mathrm d\lambda=t\,\mathrm dz$. Thus
\[
 \psi(tA)=\frac{1}{2\pi\ii}\int_{\partial\Sigma_\delta}\psi(tz)R(z,A)\dd z .
\]
This formula also gives norm continuity of $t\mapsto\psi(tA)$.
Indeed, for $\sigma=\pm\delta$ the function
$u\mapsto\psi(\e^{u+\ii\sigma})$ belongs to $L^1(\R)$.
Writing $r=\e^u$, we see that dilation by $t$ on this ray is
translation by $\log t$ in $u$. By continuity of translations in
$L^1(\R)$, for each $t_0>0$ we have
\[
 \lim_{t\to t_0}\int_0^\infty
   |\psi(tr\e^{\ii\sigma})-\psi(t_0r\e^{\ii\sigma})|
                      \,\frac{\mathrm dr}{r}=0 .
\]
Applying \eqref{cauchy2} on the two rays now gives
$\|\psi(tA)-\psi(t_0A)\|\to0$. Since $w$ is bounded and measurable,
the finite operator integral defining $T_{a,b}$ exists as a Bochner
integral in $\calL(X)$.
Moreover,
\[
\begin{aligned}
 &\int_a^b |w(t)|\int_{\partial\Sigma_\delta}
    |\psi(tz)|\,\|R(z,A)\|\,|\mathrm dz|\dt\\
 &\quad\le M_\delta\|w\|_\infty
      \sum_{\sigma=\pm\delta}\int_a^b\int_0^\infty
         |\psi(tr\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}\dt
 \le 2M_\delta\|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}\log(b/a).
\end{aligned}
\]
The inner radial integral is unchanged by the substitution $u=tr$.
Fubini's theorem for Bochner integrals therefore gives
\[
 T_{a,b}=\frac{1}{2\pi\ii}\int_{\partial\Sigma_\delta}
      \Bigl(\int_a^b w(t)\psi(tz)\dt\Bigr) R(z,A)\dd z
     =m_{a,b}(A).
\]
The last equality is the defining contour formula for $m_{a,b}(A)$,
since $m_{a,b}\in H^1(\Sigma_\theta)$.

Multiplying by $\eta(A)$ gives
$T_{a,b}\eta(A)=(\eta m_{a,b})(A)$. The symbols $m_{a,b}$
are uniformly bounded and converge pointwise to $m$. Since
$|\eta(z)|$ is integrable on the two contour rays with respect to
$|\mathrm dz|/|z|$, dominated convergence in \eqref{cauchy2} gives
\[
  \|(\eta m_{a,b})(A)-(\eta m)(A)\|\to0.
\]
This proves \eqref{regconv}.
\end{proof}

\begin{corollary}\label{basic-convergence}
Under the assumptions of Proposition~\ref{basic}, the following
assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $x\in\Dom(A)\cap\Ran(A)$ one has
\[
  \lim_{\substack{a\downarrow0\\ b\to\infty}}T_{a,b}x=m(A)x.
\]

\item Suppose that $T_{a_n,b_n}x\to y$ weakly in $X$
along some sequence $0<a_n<b_n<\infty$ with $a_n\to0$ and
$b_n\to\infty$. Then $x\in\D(m(A))$ and $m(A)x=y$.

\item If $\sup_{0<a<b<\infty}\|T_{a,b}\|\le M$, then
$\D(m(A))=X$, $\|m(A)\|\le M$, and
\[
  \lim_{\substack{a\downarrow0\\ b\to\infty}}T_{a,b}x=m(A)x
  \qquad (x\in X).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
For \textup{(i)}, write $x=\eta(A)u$ with $u\in X$.
The regularising identity gives $x\in\D(m(A))$ and
$m(A)x=(\eta m)(A)u$. Applying \eqref{regconv} to $u$ therefore gives
\[
  T_{a,b}x=T_{a,b}\eta(A)u
       \to(\eta m)(A)u=m(A)x.
\]

For \textup{(ii)}, boundedness of $\eta(A)$ gives
$\eta(A)T_{a_n,b_n}x\to\eta(A)y$ weakly. On the other hand,
Proposition~\ref{basic} identifies $T_{a_n,b_n}$ with $m_{a_n,b_n}(A)$.
It therefore commutes with $\eta(A)$, and \eqref{regconv} gives
\[
 \eta(A)T_{a_n,b_n}x=T_{a_n,b_n}\eta(A)x\to(\eta m)(A)x
 \quad\hbox{in norm}.
\]
Since the weak limit is unique, $\eta(A)y=(\eta m)(A)x$, which by
\eqref{regular} is the graph equation for $m(A)$.

For \textup{(iii)}, assume the stated uniform bound. By \textup{(i)},
\[
  \|m(A)u\|
  =\lim_{\substack{a\downarrow0\\ b\to\infty}}\|T_{a,b}u\|
  \le M\|u\|
  \qquad (u\in\Dom(A)\cap\Ran(A)).
\]
Since $\Dom(A)\cap\Ran(A)$ is dense in $X$, the restriction of $m(A)$
to this range has a bounded extension to $X$ of norm at most $M$.
The graph of the extension is contained in the graph of $m(A)$,
because $m(A)$ is closed. Hence $\D(m(A))=X$ and $\|m(A)\|\le M$.

It remains to prove convergence for every $x\in X$. For
$u\in\Dom(A)\cap\Ran(A)$ we have
\[
 \|T_{a,b}x-m(A)x\|
 \le 2M\|x-u\|+\|T_{a,b}u-m(A)u\|.
\]
By density we may make the first term arbitrarily small. For this
choice of $u$, the second term tends to zero by \textup{(i)}.
\end{proof}

\begin{corollary}\label{basic-bounded-calculus}
Under the assumptions of Proposition~\ref{basic}, suppose that $A$
has a bounded $H^\infty(\Sigma_\theta)$-calculus with bound $K_\theta$.
Then $\D(m(A))=X$ and
\[
  \lim_{\substack{a\downarrow0\\ b\to\infty}}
       \int_a^b w(t)\psi(tA)x\dt=m(A)x
       \qquad (x\in X),
\]
with convergence in the norm of $X$ as the two endpoints tend
independently to $0$ and $\infty$. Moreover,
\[
  \|m(A)\|
  \le \sup_{0<a<b<\infty}
       \Bigl\|\int_a^b w(t)\psi(tA)\dt\Bigr\|
  \le K_\theta\|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
\]
\end{corollary}

\begin{proof}
Proposition~\ref{basic} gives $m_{a,b}\in H^1(\Sigma_\theta)\cap
H^\infty(\Sigma_\theta)$. Applying the calculus bound directly to
this finite-interval symbol, we obtain
\[
  \|T_{a,b}\|=\|m_{a,b}(A)\|
  \le K_\theta\|m_{a,b}\|_{H^\infty(\Sigma_\theta)}
  \le K_\theta\|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
\]
In particular $M:=\sup_{0<a<b<\infty}\|T_{a,b}\|$ is finite.
Corollary~\ref{basic-convergence}\textup{(iii)}, with this choice
of $M$, gives convergence on $X$ and $\|m(A)\|\le M$.
\end{proof}

In Corollary~\ref{basic-bounded-calculus} we used the bounded
$H^\infty(\Sigma_\theta)$-calculus to obtain a uniform bound for the
truncations $T_{a,b}$. The weak estimate of Cowling, Doust, McIntosh
and Yagi gives another way to obtain this bound. For the dual pair
$(X,X^*)$, their estimate takes the form
\[
  \int_0^\infty |\langle\psi(tA)x,x^*\rangle|\dt
  \le K\|x\|\|x^*\|
  \qquad (x\in X,\ x^*\in X^*).
\]
Indeed, for every bounded measurable weight $w$ we then have
\[
  |\langle T_{a,b}x,x^*\rangle|
  \le \|w\|_\infty
      \int_a^b |\langle\psi(tA)x,x^*\rangle|\dt
  \le K\|w\|_\infty\|x\|\|x^*\|.
\]
Taking the supremum over $x^*$ in the dual unit ball gives
$\|T_{a,b}\|\le K\|w\|_\infty$, uniformly in $a$ and $b$.
Corollary~\ref{basic-convergence}\textup{(iii)} therefore gives
$T_{a,b}x\to m(A)x$ for every $x\in X$. This is the convergence
argument used for the character $w(t)=t^{-\ii s}$ in the proof of
\cite[Theorem~5.1]{CDMY}. In our setting, Proposition~\ref{basic}
identifies each finite integral with $m_{a,b}(A)$, and
Corollary~\ref{basic-convergence}\textup{(iii)} plays the role of
their convergence lemma \cite[Lemma~2.1]{CDMY}.

\subsection{The exact domain under a logarithmic moment}

We now return to a single prescribed weight $w$, for which the
truncations need not be uniformly bounded. For such a weight,
Corollary~\ref{basic-convergence}\textup{(ii)} already shows that if
$T_{a_n,b_n}x$ converges weakly along one exhausting sequence, then
$x\in\D(m(A))$ and the limit is $m(A)x$. The question that remains
is the converse: given $x\in\D(m(A))$, do the truncations
$T_{a,b}x$ converge to $m(A)x$ as $a\downarrow0$ and $b\to\infty$?
The next theorem gives an affirmative answer under the logarithmic
moment condition \eqref{logmom}.

\begin{theorem}\label{domain}\label{thm:main1}
Assume that $\psi$ satisfies \eqref{logmom} on a sector of angle
$\omega(A)<\theta<\pi$. For $m=\Spsi w$ one has
\[
 \begin{aligned}
 \D(m(A))&=\{x\in X:\,T_{a,b}x\text{ converges as }a\downarrow0, b\to\infty\},\\
 m(A)x&=\int_0^\infty w(t)\psi(tA)x\dt
                       \qquad(x\in\D(m(A))),
 \end{aligned}
\]
with convergence of the integral in the two-sided improper sense. For every prescribed sequence $0<a_n<b_n<\infty$ with $a_n\to0$
and $b_n\to\infty$, the following are equivalent: $x\in\D(m(A))$
and $T_{a_n,b_n}x$ converges weakly in $X$. Moreover,
\begin{equation}\label{normtest}
 m(A)\in\mathcal L(X)\quad\Longleftrightarrow\quad
      \liminf_{n\to\infty}\|T_{a_n,b_n}\|<\infty,
\end{equation}
in which case we have
\[ \|m(A)\|\le\liminf_{n\to\infty}\|T_{a_n,b_n}\|\]
\end{theorem}

To compare a truncation with the difference of two resolvents, put
\begin{equation}\label{endpoint}
 e_c(z)=\int_c^\infty w(t)\psi(tz)\dt-\frac{m(z)}{1+cz}
 \qquad(c>0,\ z\in\Sigma_\theta).
\end{equation}
Subtracting the two upper tails at $a$ and $b$ gives
\[
 m_{a,b}(z)=\Bigl(\frac1{1+az}-\frac1{1+bz}\Bigr)m(z)+e_a(z)-e_b(z).
\]
In the operator formula the rational factor gives
$(I+aA)^{-1}-(I+bA)^{-1}$. We shall therefore need $e_a(A)x\to0$
as $a\downarrow0$ and $e_b(A)x\to0$ as $b\to\infty$.

\begin{lemma}\label{tail}
Under \eqref{logmom} one has
\begin{equation}\label{envelope}
 \sup_{c>0}\|e_c\|_{H^1(\Sigma_\theta)}
       \le C_\theta\|w\|_\infty\sup_{|\sigma|<\theta}
       \int_0^\infty (1+|\log r|)|\psi(r\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}.
\end{equation}
Moreover $e_c(A)x\to0$ for every $x\in X$, both as $c\downarrow0$
and as $c\to\infty$.
\end{lemma}
\begin{proof}
The integral in \eqref{endpoint} equals
$\mathcal S_\psi(\mathbf1_{(c,\infty)}w)$, which is holomorphic on
$\Sigma_\theta$ by Proposition~\ref{basic}. The same proposition gives
holomorphy of $m$.

For $z=r\e^{\ii\sigma}\in\Sigma_\theta$ and $c>0$,
the geometric estimate \eqref{geometric}, applied to $cz$, gives
\[
 |1+cz|\ge \cos(\theta/2)(1+cr).
\]
In particular $1+cz\ne0$, so $e_c$ is holomorphic on $\Sigma_\theta$.

We first prove the uniform $H^1$ estimate \eqref{envelope}. Fix
$|\sigma|<\theta$ and again write $z=r\e^{\ii\sigma}$. For $cr\le1$
we express the upper tail as $m(z)$ minus the lower tail. This gives
\[
 e_c(z)=\frac{cz}{1+cz}m(z)-\int_0^c w(t)\psi(tz)\dt .
\]
For $cr\ge1$ we use \eqref{endpoint} itself. Applying the geometric
estimate in each case and substituting $s=tr$ in the tail integrals,
we obtain
\[
 |e_c(r\e^{\ii\sigma})|
 \le
 \begin{cases}
 \displaystyle
 \frac{cr\|m\|_\infty}{\cos(\theta/2)}
 +\|w\|_\infty\int_0^{cr}
        |\psi(s\e^{\ii\sigma})|\,\frac{\mathrm ds}{s},
       & 0<r\le 1/c,\\[8pt]
 \displaystyle
 \frac{\|m\|_\infty}{cr\cos(\theta/2)}
 +\|w\|_\infty\int_{cr}^\infty
        |\psi(s\e^{\ii\sigma})|\,\frac{\mathrm ds}{s},
       & r\ge 1/c .
 \end{cases}
\]
The two rational terms are integrable against $\mathrm dr/r$, since
\[
 \int_0^{1/c} cr\,\frac{\mathrm dr}{r}
 =\int_{1/c}^\infty \frac{1}{cr}\,\frac{\mathrm dr}{r}=1.
\]
For the lower tail, reversing the order of integration gives
 \begin{align*}
 \int_0^{1/c}\int_0^{cr}
       |\psi(s\e^{\ii\sigma})|\,\frac{\mathrm ds}{s}\frac{\mathrm dr}{r}
 &=\int_0^1 |\psi(s\e^{\ii\sigma})|
       \Bigl(\int_{s/c}^{1/c}\frac{\mathrm dr}{r}\Bigr)
       \frac{\mathrm ds}{s}
 =\int_0^1 |\psi(s\e^{\ii\sigma})|\log(1/s)\,\frac{\mathrm ds}{s}.
 \end{align*}
For the upper tail, the same interchange gives
 \begin{align*}
 \int_{1/c}^\infty\int_{cr}^\infty
       |\psi(s\e^{\ii\sigma})|\,\frac{\mathrm ds}{s}\frac{\mathrm dr}{r}
 &=\int_1^\infty |\psi(s\e^{\ii\sigma})|
       \Bigl(\int_{1/c}^{s/c}\frac{\mathrm dr}{r}\Bigr)
       \frac{\mathrm ds}{s}
 =\int_1^\infty |\psi(s\e^{\ii\sigma})|\log s\,\frac{\mathrm ds}{s}.
 \end{align*}
Consequently,
\[
 \int_0^\infty |e_c(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r}
 \le \frac{2\|m\|_\infty}{\cos(\theta/2)}
 +\|w\|_\infty\int_0^\infty
       |\log s|\,|\psi(s\e^{\ii\sigma})|\,\frac{\mathrm ds}{s}.
\]
The right-hand side is independent of $c$. Taking the supremum over
$|\sigma|<\theta$ and using \eqref{scalarbound} proves \eqref{envelope}.

It remains to prove strong convergence for $c\downarrow 0$ and $c\to\infty$. Fix
$\omega(A)<\delta<\theta$. By \eqref{cauchy2} and \eqref{envelope},
\[
 \sup_{c>0}\|e_c(A)\|
 \le \frac{M_\delta}{\pi}\sup_{c>0}\|e_c\|_{H^1(\Sigma_\theta)}
 <\infty .
\]
To prove convergence on $\Dom(A)\cap\Ran(A)$, we shall use dominated
convergence in the contour integral. We first bound $e_c$ on the sector
and identify its pointwise limits. For $z=r\e^{\ii\sigma}\in\Sigma_\theta$, the substitution $s=tr$ gives
\[
 \Bigl|\int_c^\infty w(t)\psi(tz)\dt\Bigr|
 \le \|w\|_\infty\int_{cr}^\infty
       |\psi(s\e^{\ii\sigma})|\,\frac{\mathrm ds}{s}
 \le \|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
\]
For the other term in \eqref{endpoint}, the geometric estimate and
\eqref{scalarbound} give
\[
 \Bigl|\frac{m(z)}{1+cz}\Bigr|
 \le \frac{\|m\|_\infty}{\cos(\theta/2)(1+cr)}
 \le \frac{\|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}}{\cos(\theta/2)}.
\]
Adding the bounds gives
\[
 \sup_{c>0}\|e_c\|_\infty
 \le \Bigl(1+\frac{1}{\cos(\theta/2)}\Bigr)
       \|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)}.
\]
For fixed $z$, the integral defining $m(z)$ is absolutely convergent.
Its upper tail $\int_c^\infty w(t)\psi(tz)\dt$ therefore tends to
$m(z)$ as $c\downarrow0$ and to zero as $c\to\infty$. The term
$m(z)/(1+cz)$ has the same two limits. Hence
\[
 \lim_{c\downarrow0}e_c(z)=\lim_{c\to\infty}e_c(z)=0
 \qquad(z\in\Sigma_\theta).
\]

By multiplicativity,
$e_c(A)\eta(A)=(e_c\eta)(A)$, so \eqref{cauchy2} gives
\[
 \|e_c(A)\eta(A)\|
 \le \frac{M_\delta}{2\pi}\sum_{\sigma=\pm\delta}
      \int_0^\infty
      |e_c(r\e^{\ii\sigma})|\,|\eta(r\e^{\ii\sigma})|\,
      \frac{\mathrm dr}{r}.
\]
On each ray the integrand tends pointwise to zero both as
$c\downarrow0$ and as $c\to\infty$. Since $\eta(z)=z/(1+z)^2$,
the geometric estimate with $c=1$ gives the common majorant
\[
 \frac{|e_c(r\e^{\ii\sigma})|\,|\eta(r\e^{\ii\sigma})|}{r}
 =\frac{|e_c(r\e^{\ii\sigma})|}{|1+r\e^{\ii\sigma}|^2}
 \le \frac{\sup_{d>0}\|e_d\|_\infty}
          {\cos^2(\theta/2)(1+r)^2}.
\]
The numerator is finite by the uniform scalar bound proved above,
and $\int_0^\infty(1+r)^{-2}\,\mathrm dr=1$. Dominated convergence
on the two rays therefore gives
\[
 \lim_{c\downarrow0}\|e_c(A)\eta(A)\|
 =\lim_{c\to\infty}\|e_c(A)\eta(A)\|=0 .
\]

Finally, for $x,u\in X$ we have
\[
 \|e_c(A)x\|
 \le \Bigl(\sup_{d>0}\|e_d(A)\|\Bigr)\|x-\eta(A)u\|
       +\|e_c(A)\eta(A)\|\,\|u\|.
\]
Since $\Dom(A)\cap\Ran(A)$ is dense in $X$, we may choose $u$ so that
the first term is arbitrarily small, uniformly in $c$. For this
choice of $u$, the second term tends to zero as $c\downarrow 0$ and for $c\to\infty$.
This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{domain}]
The sectorial resolvent bound on the negative axis gives
$\sup_{c>0}\|(I+cA)^{-1}\|<\infty$. For $x\in\D(A)$ we have
\[
 (I+cA)^{-1}x-x=-c(I+cA)^{-1}Ax\to0
 \qquad(c\downarrow0).
\]
If $x=Ay$ with $y\in\D(A)$, then
$(I+cA)^{-1}x=c^{-1}(y-(I+cA)^{-1}y)\to0$ as $c\to\infty$.
The uniform resolvent bound and the density of $\D(A)$ and $\Ran(A)$
extend the respective limits to every $x\in X$.

By \eqref{geometric}, the rational function
\[
 z\mapsto \frac1{1+az}-\frac1{1+bz}
 =\frac{(b-a)z}{(1+az)(1+bz)}
\]
belongs to $H^1\cap H^\infty$. Applying the multiplication rule
\eqref{module} to the scalar identity preceding Lemma~\ref{tail}, we
obtain, for $x\in\D(m(A))$,
\begin{equation}\label{decomposition}
 T_{a,b}x=\big((I+aA)^{-1}-(I+bA)^{-1}\big)m(A)x
                 +e_a(A)x-e_b(A)x .
\end{equation}
The first term tends to $m(A)x$ and the last two to zero by
Lemma~\ref{tail}. This proves norm convergence with independent
endpoints for every $x\in\D(m(A))$. Conversely, weak convergence
along even one exhausting sequence implies membership in the domain
by Corollary~\ref{basic-convergence}\textup{(ii)}.

Taking norms in \eqref{decomposition} gives the uniform graph bound
\[
 \sup_{a,b}\|T_{a,b}x\|\le
 2\sup_{c>0}\|(I+cA)^{-1}\|\,\|m(A)x\|+2\sup_{c>0}\|e_c(A)\|\,\|x\|.
\]
In particular boundedness of $m(A)$ implies uniform boundedness of
the truncations. Conversely if the lower limit in \eqref{normtest}
is finite, choose a subsequence whose norms tend to that lower limit.

For every $x\in\D(m(A))$, convergence along the chosen subsequence gives
\[
  \|m(A)x\|\le\big(\liminf_{n\to\infty}\|T_{a_n,b_n}\|\big)\|x\|.
\]
To extend the estimate to $X$, fix $x\in X$. Choose
$x_j\in\mathsf R(\eta(A))\subseteq\D(m(A))$ with
$x_j\to x$. The estimate applied to $x_j-x_k$ shows that $(m(A)x_j)_j$
is Cauchy. If its limit is $y$, closedness gives $x\in\D(m(A))$ and
$m(A)x=y$. Letting $j\to\infty$ in the estimate proves
$\|m(A)x\|\le(\liminf_{n\to\infty}\|T_{a_n,b_n}\|)\|x\|$ for every $x\in X$.
\end{proof}

\section{The Calder\'on reproducing formula revisited}\label{reproduction}

For the application to fractional powers we need the Calder\'on
reproducing formula also for kernels whose integral may be zero.
For the history of the next uniform truncation estimate we refer to the
notes to Section~10.2 of \cite{HNVW2}, which trace the argument to
McIntosh \cite{McI} and identify an approximation argument of Haase
\cite[Proposition~5.2.4]{Haase} used in the proof there.
For the full class $H^1(\Sigma_\theta)$ the estimate follows from the
Hardy--Sobolev calculus of Batty, Gomilko and Tomilov
\cite[Theorem~8.6, estimate~(8.9)]{BGTHardy}. We give an elementary
contour proof and then explain how to deduce the estimate from theirs.

\begin{theorem}\label{allrepro}
Let $h\in H^1(\Sigma_\theta)$, where $\omega(A)<\theta<\pi$. Then
\[
  \sup_{0<a<b<\infty}
  \Bigl\|\int_a^b h(tA)\dt\Bigr\|
  \le C_{A,\theta}\|h\|_{H^1(\Sigma_\theta)}.
\]
Moreover, for every $x\in X$,
\begin{equation}\label{auxiliary-reproduction}
  \lim_{\substack{a\downarrow0\\ b\to\infty}}
       \int_a^b h(tA)x\dt
  =\Bigl(\int_0^\infty h(t)\dt\Bigr)x .
\end{equation}
\end{theorem}

In particular, under the normalisation $\int_0^\infty\psi(t)\dt=1$,
the Calder\'on reproducing formula at the beginning of the introduction
holds for every $x\in X$, without any logarithmic moment condition on $\psi$.

\begin{proof}
For $0<a<b<\infty$ put
\[
 Q_{a,b}(z):=\int_a^b h(tz)\dt \qquad(z\in\Sigma_\theta).
\]
By the finite-interval estimate in the proof of
Proposition~\ref{basic} and dilation invariance of the $H^1$ norm,
\[
 \|Q_{a,b}\|_{H^1(\Sigma_\theta)}
 \le \int_a^b \|h(t\,\cdot)\|_{H^1(\Sigma_\theta)}\dt
 = \log(b/a)\,\|h\|_{H^1(\Sigma_\theta)}.
\]
Thus $Q_{a,b}\in H^1(\Sigma_\theta)$, so the Dunford integral
\eqref{cauchy1} defines $Q_{a,b}(A)$.

Applying Proposition~\ref{basic} with weight $w=1$ gives
\[
 Q_{a,b}(A)=\int_a^b h(tA)\dt .
\]
For $\omega(A)<\delta<\theta$, the Dunford estimate \eqref{cauchy2}
and the preceding $H^1$ bound give
\[
 \|Q_{a,b}(A)\|\le \frac{M_\delta}{\pi}\|Q_{a,b}\|_{H^1(\Sigma_\theta)}
 \le \frac{M_\delta}{\pi}\log(b/a)\,\|h\|_{H^1(\Sigma_\theta)}.
\]
To obtain a bound independent of $a$ and $b$, we estimate the variation
of $Q_{a,b}$ along each ray. Indeed, differentiating under the integral
leaves only the two endpoint values, since
\[
  zQ'_{a,b}(z)=\int_a^b z h'(tz)\,\mathrm dt=h(bz)-h(az).
\]
Consequently, on each ray $|\arg z|=|\sigma|<\theta$,
\[
  \int_0^\infty |Q'_{a,b}(r\e^{\ii \sigma})|\,\mathrm dr
  \le \int_0^\infty
       \bigl(|h(br\e^{\ii \sigma})|+|h(ar\e^{\ii \sigma})|\bigr)
       \,\frac{\mathrm dr}{r}
  \le 2\|h\|_{H^1(\Sigma_\theta)}.
\]
Fix
$\omega(A)<\delta<\theta$ and, for this proof, write $Q=Q_{a,b}$.
On each of the two contour rays we first replace $Q(r\e^{\pm\ii\delta})$
by $Q(r)$.
The error is controlled by integrating the angular derivative
$\ii r\e^{\ii \sigma}Q'(r\e^{\ii \sigma})$ along the intervening arc. Indeed,
the preceding ray estimate and Fubini's theorem give
\[
 \int_0^\infty |Q(r\e^{\pm\ii\delta})-Q(r)|\,\frac{\mathrm dr}{r}
 \le \int_0^\delta\int_0^\infty
          |Q'(r\e^{\pm\ii \sigma})|\,\mathrm dr\,\mathrm d\sigma
 \le 2\delta\|h\|_{H^1(\Sigma_\theta)} .
\]
For each $\sigma=\pm\delta$, the resulting error on the corresponding
ray in \eqref{cauchy1} satisfies
\[
 \frac{1}{2\pi}\int_0^\infty
 |Q(r\e^{\ii\sigma})-Q(r)|\,\|R(r\e^{\ii\sigma},A)\|\dd r
 \le \frac{M_\delta\delta}{\pi}\|h\|_{H^1(\Sigma_\theta)}.
\]

We next consider the terms containing $Q(r)$ on the two rays. In
\eqref{cauchy1} the upper ray is traversed towards zero and the lower
ray away from zero. Thus, on restricting the radial variable to
$[\varepsilon,R]$ and omitting the factor $(2\pi\ii)^{-1}$, their sum is
\[
 \int_\varepsilon^R Q(r)\big[
 \e^{-\ii\delta}R(r\e^{-\ii\delta},A)
 -\e^{\ii\delta}R(r\e^{\ii\delta},A)\big]\,\mathrm dr .
\]
To obtain a bounded primitive of the expression in brackets, let $J(r)$
be the resolvent integral along the exterior arc starting at
$r\e^{\ii\delta}$ and ending at $r\e^{-\ii\delta}$. We parametrise
this arc by increasing $\sigma$ from $\delta$ to $2\pi-\delta$, passing
through $-r$. Hence
\[
 J(r)=\int_\delta^{2\pi-\delta}\ii r\e^{\ii \sigma}R(r\e^{\ii \sigma},A)\,\mathrm d\sigma,
 \qquad
 \|J(r)\|\le (2\pi-2\delta)\sup_{|\arg z|\ge\delta}\|zR(z,A)\|.
\]
The supremum is finite by sectoriality. The resolvent is holomorphic
near the arc, so we may differentiate in operator norm under the
integral. The chain rule gives
\[
 \frac{\partial}{\partial r}
    \big[\ii r\e^{\ii \sigma}R(r\e^{\ii \sigma},A)\big]
 =\frac{\partial}{\partial \sigma}
    \big[\e^{\ii \sigma}R(r\e^{\ii \sigma},A)\big].
\]
Evaluation at the final and initial endpoints gives
$J'(r)=\e^{-\ii\delta}R(r\e^{-\ii\delta},A)
       -\e^{\ii\delta}R(r\e^{\ii\delta},A)$, as required.

Keeping the integration endpoints $a,b$ fixed, we integrate by parts:
\[
 \int_\varepsilon^R Q(r)J'(r)\,\mathrm dr
 =Q(R)J(R)-Q(\varepsilon)J(\varepsilon)
        -\int_\varepsilon^R Q'(r)J(r)\,\mathrm dr .
\]
Since $Q(r)=\int_{ar}^{br}h(u)\,\mathrm du/u$, we have
\[
 |Q(\varepsilon)|\le\int_0^{b\varepsilon}|h(u)|\,\frac{\mathrm du}{u},
 \qquad
 |Q(R)|\le\int_{aR}^\infty|h(u)|\,\frac{\mathrm du}{u}.
\]
Integrability of $h$ on the positive ray and boundedness of $J$ show
that the two boundary terms tend to zero in operator norm as
$\varepsilon\downarrow0$ and $R\to\infty$, independently. The integral
on the right converges absolutely, and we obtain
\[
 \Bigl\|\int_0^\infty Q(r)J'(r)\,\mathrm dr\Bigr\|
 =\Bigl\|\int_0^\infty Q'(r)J(r)\,\mathrm dr\Bigr\|
 \le 2\sup_{r>0}\|J(r)\|\,\|h\|_{H^1(\Sigma_\theta)} .
\]
Together with the bounds for the errors on the two rays, this proves
the uniform estimate for $Q_{a,b}(A)$.

It remains to identify the strong limit. The scalar symbol
$z\mapsto\int_0^\infty h(tz)\dt$ is constant on the positive axis
by the substitution $u=tz$, and hence on $\Sigma_\theta$ by the
identity theorem. Its value is $c=\int_0^\infty h(t)\dt$.
By \eqref{regconv}, $Q_{a,b}(A)\eta(A)\to c\eta(A)$ in operator
norm. Thus $Q_{a,b}(A)x\to cx$ for $x\in\Dom(A)\cap\Ran(A)$. The uniform
operator bound and the density of this range extend the convergence
to every $x\in X$.
\end{proof}

To deduce Theorem~\ref{allrepro} from the Hardy--Sobolev calculus of \cite{BGTHardy},
fix $\omega(A)<\delta<\theta$. In \cite[Theorem~8.6, (8.9)]{BGTHardy}
the operator bound involves $|f(\infty)|$ and the Hardy norm of
$f'$ on $\Sigma_\delta$. Their norm for the derivative uses arc length
on pairs of rays. For $f=Q_{a,b}$ the identity
$zQ'_{a,b}(z)=h(bz)-h(az)$ converts arc length into the scale
measure used here. More precisely, for $0<\sigma<\delta$,
\[
 \sum_{\alpha=\pm \sigma}\int_0^\infty |Q'_{a,b}(r\e^{\ii\alpha})|\,\mathrm dr
 \le \sum_{\alpha=\pm \sigma}\int_0^\infty
  \bigl(|h(br\e^{\ii\alpha})|+|h(ar\e^{\ii\alpha})|\bigr)
                    \,\frac{\mathrm dr}{r}
 \le 4\|h\|_{H^1(\Sigma_\theta)}.
\]
We also need a supremum bound for the scalar function $Q_{a,b}$.
For $z=r\e^{\ii\sigma}\in\Sigma_\theta$, the substitution $u=tr$ gives
\[
 |Q_{a,b}(z)|
 \le \int_{ar}^{br}|h(u\e^{\ii\sigma})|\,\frac{\mathrm du}{u}
 \le \|h\|_{H^1(\Sigma_\theta)}.
\]
Together with the estimate for $Q'_{a,b}$, this puts $Q_{a,b}$ in the
Hardy--Sobolev algebra. Moreover,
$Q_{a,b}(r)=\int_{ar}^{br}h(u)\,\mathrm du/u\to0$ as $r\to\infty$,
so the term $|f(\infty)|$ vanishes. Since $A$ is injective,
\cite[Proposition~8.1(iv)]{BGTHardy} identifies their operator with
$Q_{a,b}(A)$ in the holomorphic calculus. Estimate~(8.9) of that paper
therefore gives
\[
 \sup_{0<a<b<\infty}\|Q_{a,b}(A)\|
 \le C_{A,\delta}\|h\|_{H^1(\Sigma_\theta)} .
\]
With $c=\int_0^\infty h(t)\dt$, \eqref{regconv} gives convergence
to $cI$ on $\Dom(A)\cap\Ran(A)$. The uniform bound extends
this convergence to $X$ by density, including when $c=0$.

\section{Sharpness of the logarithmic moment condition}\label{sec:sharpness}

By Theorem~\ref{allrepro}, the unweighted integrals converge for every
$x\in X$ and every $\psi\in H^1(\Sigma_\theta)$. Under the
normalisation \eqref{normalisation} their limit is $x$. Can the logarithmic moment in
Theorem~\ref{domain} also be dispensed with for weighted integrals?
The following theorem shows that the exponent one in \eqref{logmom}
is sharp among logarithmic powers, even for a single character weight.

\begin{theorem}\label{proper}\label{bad}
Let $0<\theta<\pi$, put $u=\pi/\log 2$, and let $w(t)=t^{\ii u}$.
There exist a bounded injective sectorial operator $A$ of angle zero
with dense range on $c_0$ and a kernel $\psi\in H^1(\Sigma_\theta)$
with $\int_0^\infty\psi(t)\dt=1$ such that
\[
 \sup_{|\sigma|<\theta}\int_0^\infty (1+|\log r|)^\alpha
       |\psi(r\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}<\infty
 \qquad(0<\alpha<1),
\]
while the integral on the positive ray diverges for $\alpha=1$.
The weighted symbol $\Spsi w$ vanishes identically on $\Sigma_\theta$,
yet there exists an $x\in c_0$ for which
\[
 \sup_{N\ge1}\Bigl\|\int_{2^{-N}}^{2^N}t^{\ii u}\psi(tA)x\dt\Bigr\|=\infty .
\]
\end{theorem}
\begin{proof}
Let $s_n=e_1+\cdots+e_n$ be the summing basis of $c_0$. Its partial
sum projections satisfy
\[
  P_nx=(x_1-x_{n+1},\ldots,x_n-x_{n+1},0,\ldots),
  \qquad \|P_n\|\le2 .
\]
In particular $P_nx\to x$ for every $x\in c_0$. If $d_n\to d$
and $\sum_n|d_n-d_{n+1}|<\infty$, the norm-convergent series
$dI+\sum_n(d_n-d_{n+1})P_n$ defines a multiplier taking $s_j$ to
$d_js_j$, by telescoping.

We apply this observation first to $d_n=2^{-n}$. The resulting bounded
operator $A$ is injective by uniqueness of the basis coefficients
and has dense range because every $s_n$ belongs to its range.
For $\lambda\ne0$ with $|\arg\lambda|\ge\delta>0$, put
$d_n=\lambda/(\lambda-2^{-n})$. These coefficients tend to $1$, and
integrating the derivative of $r\mapsto\lambda/(\lambda-r)$ gives
\[
 \sum_n|d_n-d_{n+1}|
 \le \int_0^{1/2}\frac{|\lambda|}{|\lambda-r|^2}\,\mathrm dr
 \le \frac{1}{\sin^2(\delta/2)}.
\]
The last inequality follows from
$|\lambda-r|\ge\sin(\delta/2)(|\lambda|+r)$. Dividing the multiplier
with coefficients $d_n$ by $\lambda$ gives the inverse of
$\lambda I-A$, as is seen on the dense basis span. This proves
sectoriality of angle zero.

We next construct a kernel whose symbol vanishes for the character
$t^{\ii u}$. For a general kernel $p\in H^1(\Sigma_\theta)$ and a
character $w(t)=t^{\ii s}$, $s\in\R$, the symbol is given by
\begin{equation}\label{mellin}
 (\mathcal S_p w)(z)=c_p(s)z^{-\ii s}
 \qquad(z\in\Sigma_\theta),\qquad
 c_p(s):=\int_0^\infty t^{\ii s}p(t)\dt .
\end{equation}
Indeed, for $z=r>0$ the substitution $v=tr$ gives
\[
 \int_0^\infty t^{\ii s}p(tr)\dt
 =r^{-\ii s}\int_0^\infty v^{\ii s}p(v)\,\frac{\mathrm dv}{v}.
\]
By Proposition~\ref{basic} the left-hand side of \eqref{mellin} is
holomorphic on $\Sigma_\theta$. The right-hand side is holomorphic
there as well, so equality on the positive ray gives \eqref{mellin}
throughout the sector.

Put $h=\log 2$, so that $u=\pi/h$. To obtain a kernel whose
coefficient at $u$ vanishes, we take a derivative in the logarithmic
variable.
Choose $d>\pi$ and let $$g(\xi):=(d^2+\xi^2)^{-1/2}$$
on $|\operatorname{Im}\xi|<\theta<\pi$, with the branch positive on
$\R$. Set $$f(z):=z^{-\ii u}g'(\log z).$$ Factoring $d^2+\xi^2$ at
$\pm\ii d$ gives
$$|g'(\xi)|\lesssim(1+|\operatorname{Re}\xi|)^{-2}$$ on the strip,
so $f\in H^1(\Sigma_\theta)$. On the real axis
$|g'(s)|\sim |s|^{-2}$ as $|s|\to\infty$, so $f$ fails
\eqref{logmom}. Moreover,
$c_f(u)=\int_\R g'(s)\dd s=0$.

For $\lambda_n=2^{-n}$, the fundamental theorem of calculus gives
\[
 \int_a^b t^{\ii u}f(t\lambda_n)\dt
   =(-1)^n\bigl[g(\log(b\lambda_n))-g(\log(a\lambda_n))\bigr].
\]
For $a=2^{-N}$ and $b=2^N$, take
$x_N=\sum_{j=1}^N(-1)^{N+j}s_{N+j}$. Each coordinate of $x_N$ is
an alternating sum of consecutive signs, and its $2N$th coordinate
is one. Hence $\|x_N\|=1$. The truncation acts on each $s_n$ by
the scalar just computed at $\lambda_n$. When we apply it to $x_N$,
the alternating signs cancel in the first coordinate. Since $g$ is even, that coordinate equals
\[
  \sum_{j=1}^N\bigl[g(jh)-g((2N+j)h)\bigr]
  \ge \frac{1}{d+h}\sum_{j=1}^N\frac1j-\frac{1}{2h}.
\]
Thus the truncation norms are unbounded.

To normalise the kernel, set
\[
  k(z)=\tfrac12\bigl(\eta(z)+\eta(2z)\bigr),
  \qquad
  \psi(z)=f(z)+\Bigl(1-\int_0^\infty f(t)\dt\Bigr)k(z).
\]
Both dilates of $\eta$ have integral one against $\mathrm dt/t$,
and $c_k(u)=\tfrac12(1+2^{-\ii u})c_\eta(u)=0$. Hence $\psi$
is normalised and $c_\psi(u)=0$. The kernel $k$ satisfies
\eqref{logmom}, so Theorem~\ref{domain} gives strong convergence
to zero for its truncations. These truncations are therefore
uniformly bounded along the chosen sequence. Adding the corresponding
multiple of them to the truncations for $f$ leaves their norms
unbounded. The uniform boundedness principle now gives a single
$x\in c_0$ for which
\[
 \sup_N\Bigl\|\int_{2^{-N}}^{2^N}t^{\ii u}\psi(tA)x\dt\Bigr\|
   =\infty.
\]
It remains to determine how close this normalised kernel comes to
satisfying \eqref{logmom}. For $z=\e^{s+\ii\sigma}$ with
$|\sigma|<\theta$, the estimate for $g'$ gives
\[
 |f(z)|=\e^{u\sigma}|g'(s+\ii\sigma)|
 \le C_{d,\theta}\e^{\theta|u|}(1+|s|)^{-2}.
\]
By \eqref{geometric}, $|\eta(z)|\le \e^{-|s|}/\cos^2(\theta/2)$.
Since $2|z|=\e^{s+\log 2}$, we obtain
\[
 |k(z)|\le
 \frac{\e^{-|s|}+\e^{-|s+\log 2|}}{2\cos^2(\theta/2)}
 \le \frac{3\e^{-|s|}}{2\cos^2(\theta/2)} .
\]
For every $0\le\alpha<1$ it follows that
\[
 \sup_{|\sigma|<\theta}\int_0^\infty
 (1+|\log r|)^\alpha|\psi(r\e^{\ii \sigma})|\,\frac{\mathrm dr}{r}
 \le C\int_\R (1+|s|)^{\alpha-2}\dd s<\infty .
\]
On the positive ray $|f(\e^s)|=|g'(s)|\sim |s|^{-2}$ at either end.
The exponentially decaying correction leaves this asymptotic unchanged,
so the integral with $\alpha=1$ diverges. Thus one and the same
kernel satisfies every smaller logarithmic moment, although its
zero symbol has unbounded truncations on the vector just obtained.
\end{proof}

\begin{remark}
For comparison, take the regulariser $\eta(z)=z/(1+z)^2$ and a
character $w(t)=t^{\ii s}$. The kernel $\eta$ satisfies
\eqref{logmom} by \eqref{geometric}, and Euler's beta integral gives
\[
 c_\eta(s)=\Gamma(1+\ii s)\Gamma(1-\ii s)\ne0
 \qquad(s\in\R).
\]
Write $A^{-\ii s}$ for the operator assigned to $z^{-\ii s}$ by the
extended calculus. By \eqref{mellin} the operator represented by this
weight and kernel is $c_\eta(s)A^{-\ii s}$. Theorem~\ref{domain} thus
identifies the convergence domain with $\D(A^{-\ii s})$. In particular,
if $A$ fails to have bounded imaginary powers, we may choose $s$ for
which this domain is proper.

For the operator on $c_0$ in Theorem~\ref{bad} we can take $s=u$.
The calculus acts by scalar evaluation on $s_n$, so
$A^{-\ii u}s_n=(2^{-n})^{-\ii u}s_n=(-1)^ns_n$. For
$x_M=\sum_{n=1}^M(-1)^ns_n$ we have
\[
 \|x_M\|=\max_{1\le j\le M}\Big|\sum_{n=j}^M(-1)^n\Big|=1,
 \qquad
 \|A^{-\ii u}x_M\|=\Big\|\sum_{n=1}^M s_n\Big\|=M .
\]
The second norm is attained in the first coordinate. Thus $A^{-\ii u}$
is unbounded and, being closed, has proper domain. For $\eta$ the
truncations diverge precisely outside this domain. The kernel $\psi$
of Theorem~\ref{bad} gives a stronger conclusion for the very same
operator and frequency. Its weighted symbol is zero, so $m(A)=0$ on all of $c_0$,
yet the symmetric truncations are unbounded on a single vector.
\end{remark}

To compute the growth for $\psi$, write $T_N^p$ for the truncation
with kernel $p$ over $[2^{-N},2^N]$.
We first take $p=f$ and keep $h=\log 2$. On the summing basis the
calculation in the proof gives $T_N^f s_n=d_n s_n$, where
\[
 d_n=(-1)^n q_n,\qquad q_n=g((n-N)h)-g((n+N)h)\ge0.
\]
The inequality follows since $g$ is even and decreases on $[0,\infty)$.
For $M\ge 2N$, shifting the index in the two finite sums gives
\[
 \sum_{n=1}^M q_n
 =\sum_{j=1-N}^{N}g(jh)-\sum_{j=M-N+1}^{M+N}g(jh).
\]
For fixed $N$ the last sum has $2N$ terms, each tending to zero as
$M\to\infty$. In particular $(q_n)_{n\ge1}$ is summable.

For a finitely supported $x\in c_0$, its coefficient at $s_n$ is
$x_n-x_{n+1}$. Collecting the coefficients of the coordinates $x_j$
therefore gives
\[
 (T_N^f x)_r=\sum_{n\ge r}d_n(x_n-x_{n+1})
            =d_r x_r+\sum_{j>r}(d_j-d_{j-1})x_j .
\]
The norm of this row as a functional on $c_0$ is its absolute row
sum. Since successive $d_j$ have opposite signs, this sum is
\[
 |d_r|+\sum_{j>r}|d_j-d_{j-1}|
   =q_r+\sum_{j>r}(q_j+q_{j-1})=2\sum_{j\ge r}q_j.
\]
The operator norm is the supremum of these row norms, attained at the
first row. It follows that
\[
 \|T_N^f\|=2\sum_{j=1-N}^{N}g(jh)
     =2g(0)+4\sum_{j=1}^{N-1}g(jh)+2g(Nh)
     =\frac{4}{h}\log N+O(1).
\]
In the last step we used $g(jh)=(jh)^{-1}+O(j^{-3})$ and the
asymptotic for the harmonic sum. For the normalised kernel $\psi$,
the correction by $k$ in the proof of Theorem~\ref{bad} gives
\[
 \big|\|T_N^\psi\|-\|T_N^f\|\big|
 \le\Bigl|1-\int_0^\infty f(t)\dt\Bigr|\sup_{M\ge1}\|T_M^k\|<\infty,
\]
so the symmetric truncations for the normalised kernel satisfy
\begin{equation}\label{sharp:truncation-norm}
 \Bigl\|\int_{2^{-N}}^{2^N}t^{\ii u}\psi(tA)\dt\Bigr\|
   =\frac{4}{\log 2}\log N+O(1)\qquad(N\to\infty).
\end{equation}

The kernel in \eqref{sharp:truncation-norm} satisfies the logarithmic
moment estimate for every $0<\alpha<1$. On a Hilbert space we can
still arrange that the truncations are unbounded on a vector when
the kernel satisfies a logarithmic moment estimate of any prescribed
order $0\le\alpha<1$. In the following construction the
operator and the kernel depend on that order.

\begin{theorem}[A prescribed logarithmic moment on Hilbert space]
\label{thm:hilbert-logmoment}
Fix $0\le\alpha<1$ and $0<\theta<\pi$, and put $u=\pi/\log 2$.
There exist a separable Hilbert space $X$, a bounded injective
sectorial operator $A$ of angle zero with dense range on $X$, and
a normalised kernel $\psi\in H^1(\Sigma_\theta)$ such that
\[
 \sup_{|\sigma|<\theta}\int_0^\infty
 (1+|\log r|)^\alpha|\psi(r\e^{\ii\sigma})|
 \,\frac{\mathrm dr}{r}<\infty .
\]
For the weight $w(t)=t^{\ii u}$ the scalar symbol vanishes
identically, yet for some $x\in X$ one has
\[
 \sup_{N\ge1}
 \Bigl\|\int_{2^{-N}}^{2^N}t^{\ii u}\psi(tA)x\dt\Bigr\|
 =\infty .
\]
\end{theorem}

\begin{proof}
Choose $\alpha<b<q<1$. On the circle
$\mathbb T=\R/(2\pi\mathbb Z)$ consider the weight
\[
 v_q(s)=|\tan(s/2)|^q .
\]
This weight also occurs in the work of Kalton and Le Merdy on
similarity of power-bounded operators \cite[Remark~2.7]{KLM}. They
relate the basis constant of the analytic exponential system in a
weighted Hardy space to the norm of the Riesz projection
\cite[Lemma~3.3]{KLM}. Here we use the behaviour of $v_q$ near zero
and near $\pi$ to estimate the Calder\'on truncations. For $0<|s|\le1$,
\[
 v_q(s)\asymp |s|^q,\qquad v_q(\pi+s)\asymp |s|^{-q}.
\]
Both power weights satisfy the Muckenhoupt $A_2$ condition since
$-1<-q<q<1$. Away from these two points $v_q$ is bounded above
and below, and on arcs of length bounded below both $v_q$ and
$v_q^{-1}$ have bounded averages. Thus $v_q\in A_2(\mathbb T)$.

Let $X$ be the closed linear span of the functions
$e_n(s)=\e^{\ii ns}$, $n\ge1$, in $L^2(\mathbb T,v_q(s)\dd s)$.
By the weighted Fourier projection theorem of Hunt, Muckenhoupt
and Wheeden \cite{HMW}, the projection onto the nonnegative
frequencies is bounded on this weighted space. Multiplication by
$\e^{\ii ks}$ is an isometry for each integer $k$. Taking the
difference of the projections onto frequencies at least $1$ and
at least $m+1$ therefore gives a bound for the partial sum
projection onto $e_1,\ldots,e_m$ independent of $m$. The partial
sums converge on the dense polynomial span and hence on $X$.
Thus $(e_n)_{n\ge1}$ is a Schauder basis of $X$.

Set $Ae_n=2^{-n}e_n$. The multiplier argument in the proof of
Theorem~\ref{bad} applies to any Schauder basis: it uses only the
uniform bound for the partial sum projections and the variation
of the scalar coefficients. Applied first to $2^{-n}$ and then to
$\lambda/(\lambda-2^{-n})$, it shows that $A$ is bounded and
sectorial of angle zero. Uniqueness of the basis coefficients
gives injectivity, and the range contains the basis span.

For the kernel we modify the function $g$ in the proof of
Theorem~\ref{bad}. Put $h=\log 2$, choose $d>\pi$, and let
\[
 g_b(\xi)=(d^2+\xi^2)^{-b/2},\qquad
 f(z)=z^{-\ii u}g_b'(\log z),
\]
where the branch defining $g_b$ is positive on $\R$. Factoring
$d^2+\xi^2$ at $\pm\ii d$ gives, uniformly on
$|\operatorname{Im}\xi|<\theta$,
\[
 |g_b'(\xi)|\le C(1+|\operatorname{Re}\xi|)^{-1-b}.
\]
Since $\alpha<b$, substitution of $s=\log r$ gives
\[
 \sup_{|\sigma|<\theta}\int_0^\infty
 (1+|\log r|)^\alpha |f(r\e^{\ii\sigma})|
 \,\frac{\mathrm dr}{r}
 \le C\int_\R(1+|s|)^{\alpha-1-b}\dd s<\infty.
\]
Also $c_f(u)=\int_\R g_b'(s)\dd s=0$, so the weighted symbol
of $f$ vanishes by \eqref{mellin}.

Write $T_N^f$ for the truncation over $[2^{-N},2^N]$ with kernel
$f$ and weight $t^{\ii u}$. Integration on the eigenvector $e_n$,
using the evenness of $g_b$, gives
\[
 T_N^f e_n=(-1)^n a_{N,n}e_n,\qquad
 a_{N,n}=g_b((n-N)h)-g_b((n+N)h).
\]
For $N<n\le2N$, monotonicity on the positive axis gives
\[
 a_{N,n}\ge g_b(Nh)-g_b(2Nh)\ge cN^{-b}
\]
for all sufficiently large $N$. Indeed, multiplication of the
difference by $N^b$ gives the positive limit $h^{-b}(1-2^{-b})$.

Consider now $x_N=\sum_{n=N+1}^{2N}e_n$. The terms add at zero,
where the weight is small. The geometric sum formula gives
$|x_N(s)|\le\min\{N,C/|s|\}$ for $0<|s|\le\pi$. Splitting
the integral at $1/N$ and at $1$, we obtain
\[
 \|x_N\|^2
 \le C\Bigl(N^2\int_0^{1/N}s^q\dd s
       +\int_{1/N}^1s^{q-2}\dd s+1\Bigr)
 \le C' N^{1-q}.
\]
In the output the terms add near $\pi$, since
$(-1)^ne_n(\pi+y)=\e^{\ii ny}$. For $|y|\le1/(4N)$ and
$N<n\le2N$ we have $\cos(ny)\ge1/2$. Taking real parts gives
\[
 |T_N^f x_N(\pi+y)|
 \ge \tfrac12\sum_{n=N+1}^{2N}a_{N,n}\ge cN^{1-b}.
\]
Integrating over this arc and using the lower bound for the weight
near $\pi$, we conclude that
\[
 \|T_N^f x_N\|^2
 \ge cN^{2(1-b)}\int_0^{1/(4N)}y^{-q}\dd y
 \ge c' N^{2(1-b)+q-1}.
\]
Division by the estimate for $\|x_N\|^2$ gives
$\|T_N^f\|\ge cN^{q-b}$. This tends to infinity since $q>b$.

Finally take the same normalising kernel as in Theorem~\ref{bad},
\[
 k(z)=\tfrac12\big(\eta(z)+\eta(2z)\big),\qquad
 \psi=f+\Bigl(1-\int_0^\infty f(t)\dt\Bigr)k.
\]
The kernel $k$ has integral one and $c_k(u)=0$. Its power decay
gives the logarithmic moment condition \eqref{logmom}, so
Theorem~\ref{domain} gives strong convergence of $T_N^k$ to zero
on $X$. In particular $\sup_N\|T_N^k\|<\infty$. Thus $\psi$ is
normalised, has the prescribed moment and zero weighted symbol,
and its truncation norms still tend to infinity. The uniform
boundedness principle supplies a single $x\in X$ with unbounded
truncations.
\end{proof}

\section{Recovery of fractional powers on their domains}\label{sec:powers}

The examples in Section~\ref{sec:sharpness} use a character
$t^{\ii u}$ for which $c_\psi(u)=0$. We investigate next what happens when $c_\psi(u)\neq0$. We shall see that the truncations then recover
$A^{-\ii u}$ on its exact domain, even when $\psi$ has no logarithmic
moment. The same argument applies to a complex power weight $t^\beta$
provided that $z\mapsto z^\beta\psi(z)$ also belongs to
$H^1(\Sigma_\theta)$.

\subsection{The domain criterion}
We use the fractional powers of \cite[Definition~15.2.2]{HNVW3}.
For $\alpha\in\C$, the operator $A^\alpha$ is obtained by applying the
extended calculus to $z^\alpha=\exp(\alpha\log z)$, where $\log$ is
the principal logarithm. To see the domain explicitly, choose an integer
$k>|\operatorname{Re}\alpha|$. For $z\in\Sigma_\theta$ and $r=|z|$,
\eqref{geometric} gives
\[
 |\eta(z)^k z^\alpha|
 \le \frac{\e^{\theta|\operatorname{Im}\alpha|}}{\cos^{2k}(\theta/2)}
 \begin{cases}
 r^{k+\operatorname{Re}\alpha},&0<r\le1,\\
 r^{-(k-\operatorname{Re}\alpha)},&r\ge1 .
 \end{cases}
\]
Both exponents
$k\pm\operatorname{Re}\alpha$ are positive. Hence
$z\mapsto\eta(z)^k z^\alpha$ belongs to
$H^1(\Sigma_\theta)\cap H^\infty(\Sigma_\theta)$, and
\[
 x\in\D(A^\alpha),\quad A^\alpha x=y
 \quad\Longleftrightarrow\quad
 [z\mapsto\eta(z)^k z^\alpha](A)x=\eta(A)^k y.
\]

To recover $A^{-\beta}$ on its domain, we apply the reproducing
formula of Theorem~\ref{allrepro} to the kernel
$h(z)=z^\beta\psi(z)$. This gives a direct proof under our standing
sectorial hypotheses, without any boundedness assumption on the
imaginary powers of $A$.

\begin{theorem}\label{powers}
Let $\beta\in\C$ and suppose that both $\psi$ and
$h(z)=z^\beta\psi(z)$ belong to $H^1(\Sigma_\theta)$. If
$\int_0^\infty t^\beta\psi(t)\dt =:c_\beta\ne0$, then
\[
 \frac1{c_\beta}\int_0^\infty t^\beta\psi(tA)x\dt=A^{-\beta}x,
 \qquad x\in\D(A^{-\beta}).
\]
Weak convergence along any one prescribed exhausting sequence
characterises this domain. Along each such sequence boundedness of
$A^{-\beta}$ is equivalent to finiteness of the lower limit of the
truncation norms.
\end{theorem}

\begin{proof}
For $0<a<b<\infty$ put
\[
  Q_{a,b}(z)=\int_a^b h(tz)\dt,
  \qquad
  G_{a,b}(z)=\int_a^b t^\beta\psi(tz)\dt.
\]
The function $t\mapsto t^\beta$ is bounded on $(a,b)$, so its
extension by zero outside this interval is a bounded measurable
weight. Applying Proposition~\ref{basic} to $\psi$ with this weight,
and to $h$ with weight $\mathbf{1}_{(a,b)}$, we obtain
$G_{a,b},Q_{a,b}\in H^1(\Sigma_\theta)$ and
\[
  G_{a,b}(A)=\int_a^b t^\beta\psi(tA)\dt,
  \qquad
  Q_{a,b}(A)=\int_a^b h(tA)\dt .
\]
By Theorem~\ref{allrepro}, the operators $Q_{a,b}(A)$ are uniformly
bounded. Since $\int_0^\infty h(t)\dt=c_\beta$, formula
\eqref{auxiliary-reproduction} gives
\[
  Q_{a,b}(A)y\to c_\beta y
  \qquad (y\in X)
\]
as $a\downarrow0$ and $b\to\infty$ independently.

For $t>0$ the principal logarithm gives $(tz)^\beta=t^\beta z^\beta$.
Thus $G_{a,b}(z)=z^{-\beta}Q_{a,b}(z)$. The multiplication rule
\eqref{module}, applied to the symbol $z^{-\beta}$, shows that
$Q_{a,b}(A)X\subseteq\D(A^{-\beta})$ and gives the identities
\[
 \begin{aligned}
   G_{a,b}(A)x &= A^{-\beta}Q_{a,b}(A)x
      && (x\in X),\\
   G_{a,b}(A)x &= Q_{a,b}(A)A^{-\beta}x
      && (x\in\D(A^{-\beta})).
 \end{aligned}
\]
If $x\in\D(A^{-\beta})$, the second identity and strong convergence
applied to the vector $A^{-\beta}x$ give
\[
  G_{a,b}(A)x\to c_\beta A^{-\beta}x.
\]
This proves the asserted improper integral formula.

Conversely, suppose that $G_{a_n,b_n}(A)x$ converges weakly to $y$
along an exhausting sequence. Each pair
\[
 \big(Q_{a_n,b_n}(A)x,G_{a_n,b_n}(A)x\big)
\]
belongs to the graph of $A^{-\beta}$ by the first product identity.
Its first entry tends in norm to $c_\beta x$, so the pairs converge weakly
in $X\times X$ to $(c_\beta x,y)$. The graph is a norm-closed linear
subspace and is therefore weakly closed by the Hahn--Banach theorem.
It follows that $c_\beta x\in\D(A^{-\beta})$ and $A^{-\beta}(c_\beta x)=y$.
Division by $c_\beta $ gives the asserted domain and value.

It remains to prove the boundedness criterion. If $A^{-\beta}$ is
bounded on $X$, then
\[
  \|G_{a,b}(A)\|\le \|A^{-\beta}\|\,\|Q_{a,b}(A)\|,
\]
so all the truncations are uniformly bounded. Conversely, suppose that
$L:=\liminf_{n\to\infty}\|G_{a_n,b_n}(A)\|<\infty$. Choose a
subsequence $(n_j)$ along which these norms tend to $L$. For every
$x\in\D(A^{-\beta})$, convergence on the domain gives
\[
  |c_\beta |\,\|A^{-\beta}x\|
     =\lim_{j\to\infty}\|G_{a_{n_j},b_{n_j}}(A)x\|
     \le L\|x\|.
\]
To extend this estimate to $X$, fix $x\in X$ and put
$x_n=c_\beta ^{-1}Q_{a_n,b_n}(A)x$. Then $x_n\in\D(A^{-\beta})$ and
$x_n\to x$. Applying the estimate to $x_n-x_m$ shows that
$(A^{-\beta}x_n)_n$ is Cauchy. By closedness, $x\in\D(A^{-\beta})$
and $A^{-\beta}x=\lim_n A^{-\beta}x_n$. Passing to the limit in
$|c_\beta |\,\|A^{-\beta}x_n\|\le L\|x_n\|$ now gives
$\|A^{-\beta}\|\le L/|c_\beta |$.
\end{proof}

\subsection{Testing a single imaginary power}

Now we fix $s\in\R$ and take $\beta=-\ii s$ in Theorem~\ref{powers}.
Since $|z^{-\ii s}|\le\e^{\theta|s|}$ on $\Sigma_\theta$, the second
Hardy space assumption follows from $\psi\in H^1(\Sigma_\theta)$.
The coefficient in the theorem is $c_\psi(-s)$. It depends
continuously on $s$ by dominated convergence on the positive ray.
Under the normalisation \eqref{normalisation} it satisfies $c_\psi(0)=1$,
so $c_\psi(-s)$ is nonzero for all sufficiently small $|s|$. For the regulariser
$\eta$ it is nonzero at every frequency, as the calculation in
Example~\ref{kernels} shows.

In \cite[proof of Theorem~5.1]{CDMY} the absolute value
of the scalar pairing is integrated in $t$. The test below takes the
operator norm after integration at a fixed frequency, so it retains
cancellation in the truncations.
\begin{corollary}[One frequency]\label{bip:one}
Suppose $c_\psi(-s)\ne0$, and fix any $0<a_n<b_n$ with $a_n\to0$
and $b_n\to\infty$. The following conditions are equivalent.
\begin{enumerate}[\rm(1)]
\item $A^{\ii s}$ is bounded on $X$.
\item $\liminf_{n\to\infty}\big\|\int_{a_n}^{b_n} t^{-\ii s}\psi(tA)\dt\big\|<\infty$.
\item $\int_a^b t^{-\ii s}\psi(tA)x\dt$ converges as $a\downarrow0$, $b\to\infty$
for every $x\in X$.
\end{enumerate}
When these conditions hold, the limit in {\rm(3)} equals $c_\psi(-s)A^{\ii s}x$. We
also have the exact norm formula
\begin{equation}\label{bip:exactnorm}
 |c_\psi(-s)|\,\|A^{\ii s}\|=
 \sup_{\substack{x\in\Dom(A)\cap\Ran(A) \\ \|x\|\le1}}
       \lim_{\substack{a\downarrow0 \\ b\to\infty}}\Bigl\|\int_a^b t^{-\ii s}\psi(tA)x\dt\Bigr\|,
\end{equation}
where $A^{\ii s}$ is understood to have norm $+\infty$ when it is unbounded.
\end{corollary}
\begin{proof}
For $\beta=-\ii s$, the second Hardy hypothesis in Theorem~\ref{powers}
is automatic. Since $c_\psi(-s)\ne0$, that theorem gives the three
equivalent conditions and the stated limit. On $\Dom(A)\cap\Ran(A)$ each
limit on the right of \eqref{bip:exactnorm} equals
$|c_\psi(-s)|\,\|A^{\ii s}x\|$. If the supremum is finite, the
restriction of $A^{\ii s}$ to this dense range extends continuously
to $X$. Closedness of $A^{\ii s}$ puts the graph of the extension in
its graph, so the two operators agree on $X$. The supremum over the
dense unit ball then gives exactly the operator norm. This also proves
the formula when the power is unbounded.
\end{proof}

For completeness, consider a frequency $u\in\R$ at which
$c_\psi(u)=0$. Put $h(z)=z^{\ii u}\psi(z)$ and
$Q_{a,b}(z)=\int_a^b h(tz)\dt$. Since $h$ has integral zero on
the positive ray, \eqref{auxiliary-reproduction} gives
$Q_{a,b}(A)y\to0$ for every $y\in X$. The product identity in the
proof of Theorem~\ref{powers} therefore gives
\[
 \int_a^b t^{\ii u}\psi(tA)x\dt
 =Q_{a,b}(A)A^{-\ii u}x\to 0
 \qquad(x\in\D(A^{-\ii u})).
\]
If $A^{-\ii u}$ is bounded, this accounts for every $x\in X$.
If the power is unbounded, its domain is proper by the closed graph
theorem, and Theorem~\ref{bad} shows that the truncations can diverge outside it. Under the logarithmic moment condition
\eqref{logmom}, Theorem~\ref{domain} gives convergence to zero on all
of $X$, since the scalar symbol in \eqref{mellin} vanishes identically.

\subsection{Resolvent and semigroup formulas}

\begin{example}[Resolvent and semigroup kernels]\label{kernels}
For $\eta(z)=z/(1+z)^2$, the bound \eqref{geometric}, which implies
\eqref{logmom}, shows that $z^\beta\eta(z)\in H^1(\Sigma_\theta)$
when $-1<\operatorname{Re}\beta<1$. Euler's beta integral gives
\[
  \int_0^\infty t^\beta\eta(t)\dt
    =\Gamma(1+\beta)\Gamma(1-\beta).
\]
In particular, $c_\eta(u)=\pi u/\sinh(\pi u)$, interpreted as $1$ at
$u=0$.

With $t=1/\lambda$ we have $\eta(A/\lambda)=\lambda A(\lambda+A)^{-2}$, and Theorem~\ref{powers} for this kernel reads
\[
 A^{\ii s}x=\frac{\sinh(\pi s)}{\pi s}
  \int_0^\infty \lambda^{\ii s}A(\lambda+A)^{-2}x\dd\lambda
       \qquad(x\in\D(A^{\ii s})).
\]
At each frequency the theorem
also identifies the domain by convergence along any one exhausting
sequence, whether or not this imaginary power is bounded.

For $\psi(z)=z\e^{-z}$ and $\omega(A)<\theta<\pi/2$ one has
$\psi(tA)=tA\e^{-tA}$ \cite[Lemma~10.2.8]{HNVW2}. If
$0<\operatorname{Re}\alpha<1$, then for $z\in\Sigma_\theta$ and $r=|z|$,
\[
 |z^{-\alpha}\psi(z)|=|z^{1-\alpha}\e^{-z}|
 \le \e^{\theta|\operatorname{Im}\alpha|}\,r^{1-\operatorname{Re}\alpha}
        \e^{-r\cos\theta}.
\]
The right-hand side is integrable against $\mathrm dr/r$, so
$z\mapsto z^{-\alpha}\psi(z)$ belongs to $H^1(\Sigma_\theta)$. Its
integral on the positive ray is $\Gamma(1-\alpha)$. Theorem~\ref{powers}
therefore gives
\[
  A^\alpha x=\frac{1}{\Gamma(1-\alpha)}
      \int_0^\infty t^{-\alpha}A\e^{-tA}x\dd t
      \qquad (x\in\D(A^\alpha)).
\]
On $\D(A)$ this is the classical semigroup formula
\cite[Theorem~15.2.13]{HNVW3}. Convergence along any prescribed
exhausting sequence characterises the full domain $\D(A^\alpha)$.
\end{example}

\begin{example}[The formulas of Balakrishnan and Komatsu]
Let $m\ge1$ be an integer and let $0<\operatorname{Re}\alpha<m$.
We shall derive Komatsu's resolvent formula from the
Calder\'on reproducing formula and show that it holds for every
$x\in\D(A^\alpha)$. In the notation of this paper it reads
\begin{equation}\label{komatsu-resolvent}
 A^\alpha x=
 \frac{\Gamma(m)}{\Gamma(\alpha)\Gamma(m-\alpha)}
 \int_0^\infty \lambda^{\alpha-1}
       [A(\lambda+A)^{-1}]^m x\dd\lambda .
\end{equation}

When $m=1$, Euler's reflection formula gives
$1/(\Gamma(\alpha)\Gamma(1-\alpha))=\sin(\pi\alpha)/\pi$,
and \eqref{komatsu-resolvent} reduces to the Balakrishnan formula
\cite[Section~15.2]{HNVW3}. In this case the integral converges
absolutely for $x\in\D(A)$. To see this, fix such an $x$ and put
$M=\sup_{\lambda>0}\|\lambda(\lambda+A)^{-1}\|$.
Using $A(\lambda+A)^{-1}=I-\lambda(\lambda+A)^{-1}$ near zero and
$A(\lambda+A)^{-1}x=(\lambda+A)^{-1}Ax$ near infinity, we obtain
\[
 \big\|\lambda^{\alpha-1}A(\lambda+A)^{-1}x\big\|
 \le
 \begin{cases}
  (1+M)\|x\|\lambda^{\operatorname{Re}\alpha-1},&0<\lambda\le1,\\
  M\|Ax\|\lambda^{\operatorname{Re}\alpha-2},&\lambda\ge1 .
 \end{cases}
\]

Since $0<\operatorname{Re}\alpha<1$, the integral converges absolutely.
On the full domain we take it in the improper sense of \eqref{formal}.

To derive \eqref{komatsu-resolvent}, put $p(z)=(z/(1+z))^m$.
Since $p$ tends to one at infinity, it does not itself satisfy the
Hardy hypothesis in Theorem~\ref{powers}. The reproducing formula
nevertheless applies to $h(z)=z^{-\alpha}p(z)$. Indeed, for
$z\in\Sigma_\theta$ and $r=|z|$, \eqref{geometric} gives
\[
 |h(z)|\le\frac{\e^{\theta|\operatorname{Im}\alpha|}}{\cos^m(\theta/2)}
 \begin{cases}
   r^{m-\operatorname{Re}\alpha}, &0<r\le1,\\
   r^{-\operatorname{Re}\alpha}, &r\ge1 .
 \end{cases}
\]
Both bounds are integrable on their respective half-rays against
$\mathrm dr/r$. Euler's beta integral gives
\[
 c=\int_0^\infty h(t)\dt
   =\frac{\Gamma(m-\alpha)\Gamma(\alpha)}{\Gamma(m)}\ne0.
\]
Consequently $Q_{a,b}(A)x:=\int_a^b h(tA)x\dt\to cx$ for every
$x\in X$, by \eqref{auxiliary-reproduction}.

We check the graph identity needed to insert the power $A^\alpha$.
Choose an integer $k>|\operatorname{Re}\alpha|$. For each $t>0$
the scalar identity $z^\alpha h(tz)=t^{-\alpha}p(tz)$ gives
\[
 [z\mapsto\eta(z)^k z^\alpha](A)h(tA)
       =\eta(A)^k t^{-\alpha}p(tA).
\]
Here the left-hand product uses the Dunford calculus, and the
right-hand product uses its compatibility with rational functions.
The regularising graph equation for $A^\alpha$ therefore gives
$A^\alpha h(tA)x=t^{-\alpha}p(tA)x$ for all $x\in X$.
On $\D(A^\alpha)$ this also equals $h(tA)A^\alpha x$, since
$h(tA)$ commutes with both bounded operators in that graph equation.
On a compact scale interval both entries of the graph pair are
norm-continuous in $t$, by dilation continuity for $h$ and the
resolvent identity for $p$. Their integral consequently belongs to
the closed graph. With $t=1/\lambda$ this gives
\[
 A^\alpha Q_{a,b}(A)x
  =\int_{1/b}^{1/a}\lambda^{\alpha-1}[A(\lambda+A)^{-1}]^mx\dd\lambda .
\]
For $x\in\D(A^\alpha)$ the left-hand side equals
$Q_{a,b}(A)A^\alpha x\to cA^\alpha x$, proving the formula.
Conversely, if the integral on the right converges even weakly to
$y$ along one exhausting sequence, the corresponding graph pairs
converge weakly to $(cx,y)$. A closed linear subspace of
$X\times X$ is weakly closed, so $x\in\D(A^\alpha)$ and
$y=cA^\alpha x$.

In \cite[(2.1)]{KomatsuII}, Komatsu first gives
\eqref{komatsu-resolvent} as an absolutely convergent integral on
his initial space $D_1^\sigma$, where
$0<\operatorname{Re}\alpha\le\sigma<m$. He then defines
$A^\alpha$ as the closure of the operator so obtained
\cite[Definition~2.1]{KomatsuII}.
In Komatsu's domain characterisation \cite[Theorem~2.10]{KomatsuII}, the lower endpoint is fixed at zero and the upper endpoint
tends to infinity. To compare the two truncations, recall that
$M=\sup_{\lambda>0}\|\lambda(\lambda+A)^{-1}\|<\infty$. Since
$A(\lambda+A)^{-1}=I-\lambda(\lambda+A)^{-1}$, for every $x\in X$
and $\varepsilon>0$ we have
 \begin{align*}
 \int_0^\varepsilon
   \big\|\lambda^{\alpha-1}[A(\lambda+A)^{-1}]^m x\big\|\dd\lambda
 &\le (1+M)^m\|x\|\int_0^\varepsilon
                    \lambda^{\operatorname{Re}\alpha-1}\dd\lambda\\
 &=\frac{(1+M)^m}{\operatorname{Re}\alpha}
             \varepsilon^{\operatorname{Re}\alpha}\|x\|.
 \end{align*}
As $\operatorname{Re}\alpha>0$, the omitted part tends to zero in norm
as $\varepsilon\downarrow0$, independently of the upper endpoint.
Thus either choice of lower endpoint gives the same criterion for weak
convergence and the same limit. Komatsu's Theorem~2.10 likewise gives
membership in $\D(A^\alpha)$ from weak convergence along one sequence.
In the converse direction that theorem allows a possible exception for nonreal
exponents with integer real part. Under the standing hypotheses of
this paper the argument above gives strong convergence for these
exponents as well: the two inequalities $0<\operatorname{Re}\alpha<m$
are all that is needed for $h$ to be a Hardy kernel.
\end{example}

\section{Representing a prescribed holomorphic symbol}\label{sec:prescribed}

Until now the weight $w$ has been given and we have sought the
domain of the operator represented by its integral. We now prescribe
a bounded holomorphic function $F$ on $\Sigma_\sigma$ and ask for a
weight whose scalar symbol is $F$.

The proof of \cite[Theorem~4.4]{CDMY} considers an arbitrary $b\in H^\infty(\Sigma_\eta)$.
Under a lower bound on the Mellin transform of their kernel $\psi$, two bounded coefficients $\beta^+$ and $\beta^-$ are constructed
from that transform and the values of $b$ on two interior rays.
On the smaller sector $\Sigma_\mu$ of the kernel, it is shown that
\[
 b(z)=\int_0^\infty
      \bigl(\beta^+(t)+\beta^-(t)\bigr)\psi(z/t)\dt
 \qquad(z\in\Sigma_\mu).
\]
The substitution $t=1/r$ gives \eqref{scalar} with
$w(r)=\beta^+(1/r)+\beta^-(1/r)$
\cite[Lemma~2.1 and (4.1)--(4.3)]{CDMY}. Haak and Haase
\cite[Section~8.3]{HH} give the corresponding argument on a strip.

Here, we take the kernel to depend on the angle $\sigma$ of the given
symbol. The angular average in \eqref{encoding} defines
$w_F$ directly for every $F\in H^\infty(\Sigma_\sigma)$. We shall see
that $F\mapsto w_F$ is a linear contraction into $L^\infty(0,\infty)$
and that its weight reproduces $F$ throughout $\Sigma_\sigma$.
To pass to the operator
we work on an interior sector, where the kernel has a logarithmic
moment and Theorem~\ref{domain} applies.

\subsection{The angular representation}

There is a classical description of the angular average. The change of
variable $\zeta=z^{\pi/\sigma}$ takes the sector onto the slit plane $\Sigma_\pi = \C\setminus (-\infty,0]$.
In this variable the average is the contour inverse of the generalised
Stieltjes transform of order two, as in Schwarz
\cite[(8), (10) and (16)]{Schwarz}. In applying this observation one
has to show that each $F\in H^\infty(\Sigma_\sigma)$ actually has the
asserted representation. We verify the forward identity by taking a
primitive on $\Sigma_\pi$ and computing its jump from the interior
values of $H(\zeta)=F(\zeta^{\sigma/\pi})$.

\begin{theorem}[An explicit weight for $F(A)$]\label{rightinv}\label{thm:main2}
Let $\omega(A)<\sigma\le\pi$ and define
\begin{equation}\label{encoding}
 \psi_\sigma(z)=\frac{\pi}{\sigma}\frac{z^{\pi/\sigma}}{(1+z^{\pi/\sigma})^2},
 \qquad w_F(t)=\frac{1}{2\sigma}\int_{-\sigma}^\sigma
                         F(t^{-1}\e^{\ii\alpha})\dd\alpha
 \quad(t>0).
\end{equation}
If $F\in\HS(\Sigma_\sigma)$, then
$\|w_F\|_\infty\le\|F\|_{\infty,\Sigma_\sigma}$ and
\begin{equation}\label{inv}
 F(z)=\int_0^\infty w_F(t)\psi_\sigma(tz)\dt
 \qquad(z\in\Sigma_\sigma).
\end{equation}
The angular integral uses interior values only. For all $x\in\D(F(A))$,
\begin{equation}\label{representation}
 F(A)x=\int_0^\infty w_F(t)\psi_\sigma(tA)x\dt .
\end{equation}
Weak convergence of the truncations along any one exhausting sequence
characterises this domain.
\end{theorem}
\begin{proof}
Put $q=\pi/\sigma$. With principal arguments the map $z\mapsto z^q$
is a bijection from $\Sigma_\sigma$ onto the slit plane $\Sigma_\pi$, with holomorphic inverse
$\zeta\mapsto\zeta^{1/q}$. Put $H(\zeta)=F(\zeta^{1/q})$. For $r>0$
the substitution $\alpha=q\vartheta$ in \eqref{encoding} gives
\[
 B(r):=w_F(r^{-1/q})
     =\frac{1}{2\pi}\int_{-\pi}^{\pi} H(r\e^{\ii\alpha})\dd\alpha .
\]
The integrand is continuous on the open interval and bounded by
$\|F\|_\infty$. Thus $B$ is well defined, and dominated convergence
gives continuity in $r$. In particular $w_F$ is measurable and
$\|w_F\|_\infty\le\|F\|_\infty$.

Fix $z\in\Sigma_\sigma$ and write $\zeta=z^q$. On substituting
$r=t^{-q}$ we have $\mathrm dt/t=-\mathrm dr/(qr)$ and
$\psi_\sigma(tz)=q\zeta r/(r+\zeta)^2$. Thus the scalar assertion
amounts to
\begin{equation}\label{stieltjes-two}
 \frac{H(\zeta)}{\zeta}=\int_0^\infty\frac{B(r)}{(r+\zeta)^2}\,\mathrm dr
       \qquad(\zeta\in\Sigma_\pi).
\end{equation}
In the notation of \cite[(16)]{Schwarz}, the inverse at order two is the
integral of the transform, divided by $2\pi\ii$, around a counterclockwise contour
starting and ending at $-r$. For $H(\lambda)/\lambda$ and the circular path
$C_r$, parametrised by $\lambda=r\e^{\ii\alpha}$ for $-\pi<\alpha<\pi$,
this gives
\[
 \frac{1}{2\pi\ii}\int_{C_r}\frac{H(\lambda)}{\lambda}\,\mathrm d\lambda
     =\frac{1}{2\pi}\int_{-\pi}^\pi H(r\e^{\ii\alpha})\,\mathrm d\alpha=B(r).
\]
It remains to show that transforming this $B$ gives back $H(\zeta)/\zeta$.
For fixed $\zeta\in\Sigma_\pi$, the elementary inequality
$|r+\zeta|\ge\cos(\arg(\zeta)/2)(r+|\zeta|)$ gives
\[
 \Bigl|\frac{B(r)}{(r+\zeta)^2}\Bigr|
 \le \frac{\|H\|_\infty}{\cos^2(\arg(\zeta)/2)(r+|\zeta|)^2}
 \qquad (r>0).
\]
This bound is integrable in $r$. We identify the integral by Cauchy's formula.

The slit plane is simply connected. Let $P$ be the primitive of
$\lambda\mapsto H(\lambda)/\lambda$ with $P(1)=0$. Integrating first
from $1$ to $r$ along the positive real axis and then along the circle
of radius $r$ gives, for $|\alpha|<\pi$,
\[
 P(r\e^{\ii\alpha})
 =\int_1^r H(u)\,\frac{\mathrm du}{u}
     +\ii\int_0^\alpha H(r\e^{\ii \vartheta})\,\mathrm d\vartheta.
\]
Consequently, for $r>0$ and $|\alpha|,|\alpha'|<\pi$,
\[
 \begin{aligned}
 |P(r\e^{\ii\alpha})|&\le\|H\|_\infty(|\log r|+\pi),\\
 |P(r\e^{\ii\alpha})-P(r\e^{\ii\alpha'})|
     &\le\|H\|_\infty|\alpha-\alpha'|.
 \end{aligned}
\]
The second estimate gives the one-sided limits $P_\pm(r)$ as
$\alpha\to\pm\pi$, and their difference is
\[
 P_+(r)-P_-(r)=\ii\int_{-\pi}^{\pi}H(r\e^{\ii \vartheta})\,\mathrm d\vartheta
                =2\pi\ii B(r).
\]
In particular we have obtained the jump from interior values of $H$.

Choose $0<\varepsilon<|\zeta|/2$ and $R>2|\zeta|$. For sufficiently
small $\tau>0$, the point $\zeta$ is inside the annular sector
$\varepsilon<|\lambda|<R$, $|\arg\lambda|<\pi-\tau$. Cauchy's derivative
formula represents $P'(\zeta)$ as $1/(2\pi\ii)$ times the integral of
$P(\lambda)/(\lambda-\zeta)^2$ over its positively oriented boundary.
The upper radial segment is traversed from radius $R$ to radius
$\varepsilon$, the lower one from $\varepsilon$ to $R$. As $\tau\downarrow0$
both radial line elements, parametrised by increasing $r$, tend to
$-\mathrm dr$. The sum of the two integrals thus tends to
\[
 \int_\varepsilon^R\frac{P_+(r)-P_-(r)}{(r+\zeta)^2}\,\mathrm dr .
\]
Indeed, let $d$ be the distance from $\zeta$ to $(-\infty,0]$.
For $\varepsilon\le r\le R$ and $R\tau<d/2$, put
$\lambda=r\e^{\pm\ii(\pi-\tau)}$. Then $|\lambda+r|\le R\tau$, so
\[
 |\lambda-\zeta|\ge d-R\tau\ge d/2,\qquad
 \frac{|P(\lambda)|}{|\lambda-\zeta|^2}
 \le \frac{4\|H\|_\infty}{d^2}(|\log r|+\pi).
\]
This majorant is integrable on $[\varepsilon,R]$, so dominated
convergence applies on the two radial segments.

Denote the circular arcs of the annular sector by
$\Gamma_{\varepsilon,\tau}$ and $\Gamma_{R,\tau}$, indexed by radius.
On the inner arc $|\lambda-\zeta|\ge|\zeta|/2$, and on the outer arc
$|\lambda-\zeta|\ge R/2$. Using the bound on $P$ and the arc lengths
$2(\pi-\tau)\varepsilon$ and $2(\pi-\tau)R$, we obtain
 \begin{align*}
 \Bigl|\frac{1}{2\pi\ii}\int_{\Gamma_{\varepsilon,\tau}}
           \frac{P(\lambda)}{(\lambda-\zeta)^2}\dd\lambda\Bigr|
 &\le \frac{4\|H\|_\infty}{|\zeta|^2}\,
       \varepsilon(|\log\varepsilon|+\pi)
    \to 0 \ \ \hbox{as} \ \varepsilon\downarrow 0,\\
 \Bigl|\frac{1}{2\pi\ii}\int_{\Gamma_{R,\tau}}
           \frac{P(\lambda)}{(\lambda-\zeta)^2}\dd\lambda\Bigr|
 &\le 4\|H\|_\infty\frac{|\log R|+\pi}{R}
    \to 0 \ \ \hbox{as} \ R\to\infty.
 \end{align*}
The bounds are uniform in $\tau$.
Letting $\varepsilon\downarrow0$ and $R\to\infty$ and using the
jump formula therefore gives \eqref{stieltjes-two}, since
$P'(\zeta)=H(\zeta)/\zeta$. Reversing the change of variables proves
\eqref{inv}. The contractive estimate is attained for $F=1$, for
which $w_F=1$.

Finally choose $\omega(A)<\theta<\sigma$. Inequality \eqref{geometric}
applied to $z^q$ shows that on $\Sigma_\theta$,
\[
 |\psi_\sigma(z)|\le
 \frac{q}{\cos^2(q\theta/2)}\min\{|z|^q,|z|^{-q}\}.
\]
Thus $\psi_\sigma$ belongs to $H^1(\Sigma_\theta)$ and satisfies
\eqref{logmom}. Substituting $v=t^q$ gives
$\int_0^\infty\psi_\sigma(t)\dt=\int_0^\infty(1+v)^{-2}\,\mathrm dv=1$.
By \eqref{inv} the symbol on this smaller sector is the restriction
of $F$, and the extended calculus is independent of this restriction.
Theorem~\ref{domain} now proves \eqref{representation} and the assertion
about each prescribed exhausting sequence.
\end{proof}

At $\sigma=\pi/2$ the kernel in \eqref{inv} is
$2z^2/(1+z^2)^2$. Hyt\"onen \cite[Lemma~8.2 and (8.1)]{Hyt} represents
the same half-plane symbols using $z\e^{-z}$ and a weight
satisfying $$\sup_{T>0}T^{-1}\int_0^T |w(t)|^2\dd t<\infty.$$
Haak and Haase \cite[Section~8.4, Theorem~8.8 and Remark~8.9]{HH}
construct coefficients by inverse Laplace transformation for
$z^{\alpha+\beta}\e^{-2z}$, where $\alpha,\beta>0$. Their coefficients
are bounded for symbols on sectors of angle greater than $\pi/2$,
and also on the half-plane when $\alpha+\beta>1$.

For $F,G\in H^\infty(\Sigma_\sigma)$, the integral in
\eqref{representation} with weight $w_{FG}$ converges precisely
on $\D((FG)(A))$. To compare its value with the composition
$F(A)G(A)$, recall the product rule for the extended calculus
\cite[Propositions~15.1.12(2) and~15.1.14(2)]{HNVW3}. It gives
\[
 \D(F(A)G(A))=\D(G(A))\cap\D((FG)(A)),\qquad
 \overline{F(A)G(A)}=(FG)(A).
\]
Thus, for $x\in\D((FG)(A))$, the integral equals $F(A)G(A)x$
whenever $x$ also belongs to $\D(G(A))$.

\subsection{Tests for boundedness of the calculus}

\begin{corollary}\label{cor:prescribed-tests}
Let $\omega(A)<\sigma\le\pi$, and let $\psi_\sigma$ and $w_F$ be given
by \eqref{encoding}. Then $A$ has a bounded $H^\infty(\Sigma_\sigma)$-calculus
if and only if
\begin{equation}\label{testh}
 \sup_{\|F\|_{\infty,\Sigma_\sigma}\le1}\ \sup_{0<a<b<\infty}
                                \Bigl\|\int_a^b w_F(t)\psi_\sigma(tA)\dt\Bigr\|<\infty .
\end{equation}
\end{corollary}

\begin{proof}
Suppose that $\|F(A)\|\le C\|F\|_{\infty,\Sigma_\sigma}$ for all
$F\in H^\infty(\Sigma_\sigma)$. On a fixed intermediate sector, the
graph-norm estimate in the proof of Theorem~\ref{domain} gives
 \begin{align*}
 \Bigl\|\int_a^b w_F(t)\psi_\sigma(tA)x\dt\Bigr\|
 &\le C_1\|F(A)x\|+C_2\|w_F\|_\infty\|x\|
 \le (C_1 C+C_2)\|F\|_{\infty,\Sigma_\sigma}\|x\|.
 \end{align*}
Here $C_1,C_2$ are independent of $a,b,F$, and the last inequality
uses \eqref{encoding}. This proves \eqref{testh}. Conversely, suppose
the supremum in \eqref{testh} equals $K<\infty$. Along any exhausting
sequence the norm estimate of Theorem~\ref{domain} and linearity of
$F\mapsto w_F$ give
\[
 \|F(A)\|\le\liminf_{n\to\infty}
 \Bigl\|\int_{a_n}^{b_n} w_F(t)\psi_\sigma(tA)\dt\Bigr\|
 \le K\|F\|_{\infty,\Sigma_\sigma}.\qedhere
\]
\end{proof}

Corollary~\ref{cor:prescribed-tests} tests only the weights $w_F$
with $\|F\|_{\infty,\Sigma_\sigma}\le1$. For these weights the
symbol is $F$ on the whole sector $\Sigma_\sigma$ by \eqref{inv}.
Consider now an arbitrary bounded measurable weight $w$. For every
$0<\theta<\sigma$ we have $\psi_\sigma\in H^1(\Sigma_\theta)$,
so the scalar part of Proposition~\ref{basic} gives
\[
 \|\mathcal S_{\psi_\sigma}w\|_{H^\infty(\Sigma_\theta)}
 \le \|w\|_\infty\|\psi_\sigma\|_{H^1(\Sigma_\theta)}.
\]
The same integral defines the symbol on each of these sectors, whose
union is $\Sigma_\sigma$. Thus the symbol is holomorphic throughout
$\Sigma_\sigma$. To see that it can be unbounded there, take
$w=\mathbf1_{(1,\infty)}$ and put $q=\pi/\sigma$. Then
\[
 \int_1^\infty\psi_\sigma(tz)\dt
 =-\int_1^\infty\frac{\mathrm d}{\mathrm dt}
                  \frac{1}{1+(tz)^q}\dd t
 =\frac{1}{1+z^q}.
\]
On each strictly smaller sector, \eqref{geometric} gives
\[
 \sup_{z\in\Sigma_\theta}\frac{1}{|1+z^q|}
 \le\frac{1}{\cos(q\theta/2)}\qquad(0<\theta<\sigma).
\]
Along the unit circle in the prescribed sector,
\[
 \frac{1}{|1+(\e^{\ii\alpha})^q|}
 =\frac{1}{2\cos(q\alpha/2)}
 \to \infty\qquad(\alpha\uparrow\sigma).
\]

We next ask what the supremum of the truncation norms measures if we admit
every weight $w$ with $\|w\|_\infty\le1$. For a general kernel
$\psi\in H^1(\Sigma_\theta)$ it gives the optimal constant in the weak
estimate $W(\psi)$ of Cowling, Doust, McIntosh and Yagi
\cite[Section~4]{CDMY}, taken for the dual pair $(X,X^*)$.

\begin{proposition}\label{weak}
Let $\psi\in H^1(\Sigma_\theta)$. Then
\begin{equation}\label{weakconstant}
\begin{aligned}
 C_\psi(A)
 &:=\sup_{\|x\|\le1,\,\|x^*\|\le1}
       \int_0^\infty |\langle\psi(tA)x,x^*\rangle|\dt\\
 &=\sup_{\|w\|_\infty\le1}\ \sup_{0<a<b<\infty}
       \Bigl\|\int_a^b w(t)\psi(tA)\dt\Bigr\|
  =\sup_{\|w\|_\infty\le1}\|(\Spsi w)(A)\|.
\end{aligned}
\end{equation}
In the last supremum an unbounded operator has norm $+\infty$.
These quantities are finite if and only if
$\D((\Spsi w)(A))=X$ for every bounded measurable weight $w$.
\end{proposition}

\begin{proof}
Fix $x\in X$ and $x^*\in X^*$, and put
$g(t)=\langle\psi(tA)x,x^*\rangle$. Taking
$w(t)=\overline{g(t)}/|g(t)|$ where $g(t)\ne0$ and $w(t)=0$
elsewhere, we obtain
\[
 \sup_{\|w\|_\infty\le1}
       \Bigl|\int_a^b w(t)g(t)\dt\Bigr|
   =\int_a^b |g(t)|\dt .
\]
Indeed, this choice attains the right-hand side, and the triangle
inequality gives the upper bound for every $w$ in the unit ball.
Taking suprema over $x$ and $x^*$ in their respective unit balls
and exhausting $(0,\infty)$ proves the first equality.

Every truncation is the full operator for the weight
$\mathbf1_{(a,b)}w$, by Proposition~\ref{basic}. Its norm is
therefore bounded by the last supremum in \eqref{weakconstant}
when $\|w\|_\infty\le1$. Conversely, if the middle supremum is
finite, Corollary~\ref{basic-convergence} gives strong convergence
on $X$ for each such $w$, with the same bound for the limit
$(\Spsi w)(A)$. This proves the second equality.

Suppose finally that every $(\Spsi w)(A)$ is everywhere defined.
Each of these operators is bounded by the closed graph theorem.
To obtain a common bound, consider the linear map
$w\mapsto(\Spsi w)(A)$ from $L^\infty(0,\infty)$ to
$\mathcal L(X)$. If $w_n\to w$ in $L^\infty$ and
$(\Spsi w_n)(A)\to T$ in operator norm, then \eqref{scalarbound}
gives uniform convergence of the scalar symbols on $\Sigma_\theta$.
Multiplication by the regulariser and the contour estimate give
\[
 \eta(A)T
   =\lim_{n\to\infty}[\eta(\Spsi w_n)](A)
   =[\eta(\Spsi w)](A)
   =\eta(A)(\Spsi w)(A).
\]
Since $\eta(A)$ is injective, $T=(\Spsi w)(A)$. The map thus has
closed graph and is bounded, as required.
\end{proof}

Now let $\omega(A)<\sigma\le\pi$ and take $\psi_\sigma$ from
\eqref{encoding}. If $C_{\psi_\sigma}(A)<\infty$, then $A$ has
a bounded $H^\infty(\Sigma_\sigma)$-calculus, with
\[
 \|F(A)\|\le C_{\psi_\sigma}(A)\|F\|_{\infty,\Sigma_\sigma}
 \qquad(F\in H^\infty(\Sigma_\sigma)).
\]
Indeed, choose $\omega(A)<\theta<\sigma$. By
Theorem~\ref{rightinv}, the symbol of $w_F$ for $\psi_\sigma$ on
$\Sigma_\theta$ is $F|_{\Sigma_\theta}$. Proposition~\ref{weak}
therefore gives
\[
 \|F(A)\|\le C_{\psi_\sigma}(A)\|w_F\|_\infty
            \le C_{\psi_\sigma}(A)\|F\|_{\infty,\Sigma_\sigma}.
\]
A bounded calculus on an interior sector gives a sufficient
condition for this weak estimate. Indeed, suppose that
$\omega(A)<\theta<\sigma$ and that $A$ has a bounded
$H^\infty(\Sigma_\theta)$-calculus with bound $K_\theta$. For every
$\psi\in H^1(\Sigma_\theta)$, \eqref{scalarbound} and
\eqref{weakconstant} give
\[
 C_\psi(A)\le K_\theta\|\psi\|_{H^1(\Sigma_\theta)}.
\]
In particular this holds for $\psi=\psi_\sigma$, since the kernel
belongs to $H^1(\Sigma_\theta)$ for every $\theta<\sigma$.

For comparison, suppose that $\omega(A)<\mu<\nu<\pi$ and that
$\psi$ has power decay on $\Sigma_\mu$. If its Mellin coefficient
satisfies $|c_\psi(s)|\ge c\e^{-\nu|s|}$ for all $s\in\R$ and some
$c>0$, then Cowling, Doust, McIntosh and Yagi deduce from $W(\psi)$
a bounded calculus on $\Sigma_\eta$ whenever $2\nu-\mu<\eta<\pi$
\cite[Definition~4.3 and Theorem~4.4]{CDMY}. If the same kernel has
power decay on every sector of angle less than $\nu$, one may take
$\mu$ arbitrarily close to $\nu$. This gives a bounded calculus on
every $\Sigma_\eta$ with $\nu<\eta<\pi$ \cite[Corollary~4.5]{CDMY}.

For $\psi_\sigma$ with $\sigma<\pi$, the following calculation
verifies this lower bound with $\nu=\sigma$. Under $W(\psi_\sigma)$
the angular representation \eqref{inv} gives the calculus bound on
$\Sigma_\sigma$ itself, also when $\sigma=\pi$.

\begin{example}\label{ex:angular-character}
The choice $F(z)=z^{-\ii u}$ gives
$$w_F(t)=t^{\ii u}\sinh(\sigma u)/(\sigma u).$$ The quotient is understood to have value one at $u=0$. The angular average supplies the reciprocal of
the Mellin coefficient. Indeed substituting $v=t^q$ with $q=\pi/\sigma$ in \eqref{mellin}
gives $c_{\psi_\sigma}(u)=\Gamma(1+\ii u/q)\Gamma(1-\ii u/q)
=\sigma u/\sinh(\sigma u)$.
\end{example}

\section{Imaginary powers and square functions at a prescribed angle}\label{squares}

Corollary~\ref{bip:one} tests one imaginary power at a time.
For the kernel $\psi_\sigma$, the weak estimate in
\eqref{weakconstant} bounds the truncations for all character weights
with the same constant. Example~\ref{ex:angular-character} gives
the Mellin coefficient by which we must divide to recover $A^{\ii s}$.

\subsection{Growth of the imaginary powers}\label{bip}

We say that $A$ {\em has bounded imaginary powers} if each operator $A^{\ii s}$,
$s\in\R$, is bounded on $X$. These powers then form a strongly
continuous group \cite[Proposition~15.3.5]{HNVW3}. We write
$\omega_{\mathrm{BIP}}(A)$ for the infimum of the $\tau\ge0$ for
which $\|A^{\ii s}\|\le M\e^{\tau|s|}$ for every $s\in\R$ and some
$M\ge1$.

\begin{theorem}\label{bip:angle}
Let $\omega(A)<\sigma\le\pi$. If $C_{\psi_\sigma}(A)<\infty$, then
$A$ has bounded imaginary powers, $\omega_{\mathrm{BIP}}(A)<\sigma$,
and
\begin{equation}\label{bip:sinh}
 \|A^{\ii s}\|\le C_{\psi_\sigma}(A)
                  \frac{\sinh(\sigma s)}{\sigma s}\qquad(s\in\R),
\end{equation}
with the quotient interpreted as $1$ at zero.
\end{theorem}

The estimate \eqref{bip:sinh} is the specialisation to $\psi_\sigma$ of
the character-weight argument in \cite[proof of Theorem~5.1]{CDMY}.
Before bounding the reciprocal Mellin coefficient by an exponential,
that argument gives $|c_\psi(-s)|\,\|A^{\ii s}\|\le C_\psi(A)$
whenever $c_\psi(-s)\ne0$. For $\psi_\pi(z)=z/(1+z)^2$ the
coefficient is computed in \cite[Example~4.9]{CDMY}. The substitution
$r=t^{\pi/\sigma}$ gives the factor in \eqref{bip:sinh} for general
$\sigma$. The factor
$\sinh(\sigma s)/(\sigma s)$ is of order $o(\e^{\sigma|s|})$ as $|s|\to\infty$.
The group law turns this gain into the strict inequality for
$\omega_{\mathrm{BIP}}(A)$.

\begin{proof}
For $w(t)=t^{-\ii s}$, the scalar symbol is
$c_{\psi_\sigma}(-s)z^{\ii s}$ by \eqref{mellin}.
By Example~\ref{ex:angular-character},
$c_{\psi_\sigma}(-s)=\sigma s/\sinh(\sigma s)$, with value one at
$s=0$. In particular, this coefficient is strictly positive.
Proposition~\ref{weak} therefore gives
\eqref{bip:sinh} and boundedness of each power.

Assume $X\ne\{0\}$. Since
$\e^{-\sigma R}\sinh(\sigma R)/(\sigma R)\to0$ as $R\to\infty$,
there is an $R>0$ such that
\[
 D=\max\{\|A^{\ii R}\|,\|A^{-\ii R}\|\}<\e^{\sigma R}.
\]
The two operators are inverses, so $D\ge1$. Write $|s|=nR+r$
with $0\le r<R$. By the group law,
\[
 \|A^{\ii s}\|\le D^n\sup_{|t|\le R}\|A^{\ii t}\|
 \le \e^{|s|(\log D)/R}\sup_{|t|\le R}\|A^{\ii t}\|.
\]
The supremum is finite by \eqref{bip:sinh}, and $(\log D)/R<\sigma$.
\end{proof}

\subsection{Paired square function estimates on Hilbert space}

Suppose now that $X$ is a Hilbert space. To recover the weak
estimate from a growth bound on the imaginary powers, we use the
holomorphic square root of $\psi_\sigma$ that is positive on
$(0,\infty)$. Put $q=\pi/\sigma$ and take
\[
 \rho_\sigma(z)=\sqrt q\,\frac{z^{q/2}}{1+z^q},
 \qquad \rho_\sigma^2=\psi_\sigma .
\]
On every interior sector $\Sigma_\theta$, $\theta<\sigma$, the
geometric estimate \eqref{geometric} gives
\[
 |\rho_\sigma(z)|\le
 \frac{\sqrt q}{\cos(q\theta/2)}
       \min\{|z|^{q/2},|z|^{-q/2}\}.
\]
In particular $\rho_\sigma\in H^1(\Sigma_\theta)$. For
this kernel the paired square function estimates take the form
\begin{equation}\label{upper}
\begin{aligned}
 \Bigl(\int_0^\infty\|\rho_\sigma(tA)x\|^2\dt\Bigr)^{1/2}
      &\le M\|x\|,\\
 \Bigl(\int_0^\infty\|\rho_\sigma(tA)^*y\|^2\dt\Bigr)^{1/2}
      &\le M_*\|y\|
\end{aligned}
\qquad (x,y\in X).
\end{equation}

\begin{corollary}\label{cor:hilbert-powers}
Let $A$ satisfy the standing assumptions on a Hilbert space $X$, and
let $\omega(A)<\sigma\le\pi$. The following assertions are equivalent.
\begin{enumerate}[\rm(1)]
\item The weak estimate holds for $\psi_\sigma$, that is,
      $C_{\psi_\sigma}(A)<\infty$.
\item Both estimates in \eqref{upper} hold for some finite constants
      $M$ and $M_*$.
\item $A$ has bounded imaginary powers with $\omega_{\mathrm{BIP}}(A)<\sigma$.
\end{enumerate}
If \textup{(2)} holds, then $C_{\psi_\sigma}(A)\le MM_*$. In
particular, $MM_*$ is a bound for the $H^\infty(\Sigma_\sigma)$-calculus
and may replace $C_{\psi_\sigma}(A)$ in \eqref{bip:sinh}.
\end{corollary}

\begin{proof}
The implication $\textup{(1)}\Rightarrow\textup{(3)}$ is
Theorem~\ref{bip:angle}. Suppose that \textup{(2)} holds. By multiplicativity of the elementary calculus and the
Cauchy--Schwarz inequality,
\[
\begin{aligned}
 \int_0^\infty|\langle\psi_\sigma(tA)x,y\rangle|\dt
 &=\int_0^\infty
   |\langle\rho_\sigma(tA)x,\rho_\sigma(tA)^*y\rangle|\dt\\
 &\le MM_*\|x\|\|y\|.
\end{aligned}
\]
Taking the supremum over unit
vectors $x,y$ proves \textup{(1)} with $C_{\psi_\sigma}(A)\le MM_*$. The
calculus bound follows from Proposition~\ref{weak} and
\eqref{inv}, and the bound for the powers follows from
Theorem~\ref{bip:angle}.

For the implication $\textup{(3)}\Rightarrow\textup{(2)}$ we first establish a
Plancherel identity on $\Dom(A)\cap\Ran(A)$. This is the Mellin argument used
by Kalton and Weis for resolvent square functions
\cite[proof of Theorem~2.1]{KW}. In the present case it gives
\begin{equation}\label{bip:rho}
 \int_0^\infty\|\rho_\sigma(tA)x\|^2\dt
   =\frac{\sigma}{2}\int_\R
        \frac{\|A^{\ii s}x\|^2}{\cosh^2(\sigma s)}\dd s
             \qquad(x\in\Dom(A)\cap\Ran(A)).
\end{equation}
To verify the identity, write $x=\eta(A)y$ and choose
$\omega(A)<\delta<\sigma$. By the product rule and \eqref{cauchy1},
\[
 \int_0^\infty\|\rho_\sigma(tA)x\|\dt
 \le \frac{M_\delta\|y\|}{2\pi}
   \sum_{\vartheta=\pm\delta}\int_0^\infty |\eta(r\e^{\ii \vartheta})|
     \Bigl(\int_0^\infty|\rho_\sigma(tr\e^{\ii \vartheta})|\dt\Bigr)
     \frac{\mathrm dr}{r}<\infty .
\]
Indeed, for $\delta<\theta<\sigma$, $\vartheta=\pm\delta$ and $r>0$,
the substitution $u=tr$ gives
\[
 \int_0^\infty|\rho_\sigma(tr\e^{\ii\vartheta})|\dt
 =\int_0^\infty|\rho_\sigma(u\e^{\ii\vartheta})|\,\frac{\mathrm du}{u}
 \le\|\rho_\sigma\|_{H^1(\Sigma_\theta)} .
\]
By \eqref{cauchy2} we also have
$\sup_{t>0}\|\rho_\sigma(tA)\|\le(M_\delta/\pi)\|\rho_\sigma\|_{H^1(\Sigma_\theta)}$.
Consequently $v\mapsto\rho_\sigma(\e^v A)x$ lies in both $L^1$ and
$L^2$.

Taking the Fourier transform in $v$ and substituting
$t=\e^v$, we obtain
\[
 \int_\R \e^{-\ii sv}\rho_\sigma(\e^v A)x\,\mathrm dv
   =\int_0^\infty t^{-\ii s}\rho_\sigma(tA)x\dt .
\]
For this character the scalar symbol is
$c_{\rho_\sigma}(-s)z^{\ii s}$ by \eqref{mellin}. Since
$x\in\Dom(A)\cap\Ran(A)$, Corollary~\ref{basic-convergence}\textup{(i)}
identifies the limit of the truncations on the right with
$c_{\rho_\sigma}(-s)A^{\ii s}x$.

For $q=\pi/\sigma$, the substitution $r=t^q$
and Euler's beta integral give
\[
 c_{\rho_\sigma}(-s)
   =\frac{1}{\sqrt q}\int_0^\infty
        \frac{r^{1/2-\ii s/q}}{1+r}\,\frac{\mathrm dr}{r}
   =\frac{\sqrt{\pi\sigma}}{\cosh(\sigma s)}.
\]
Plancherel's theorem now gives \eqref{bip:rho}.

Now assume \textup{(3). By the definition of
$\omega_{\mathrm{BIP}}(A)$ there exist $0\le\tau<\sigma$ and $B\ge1$
such that $\|A^{\ii s}\|\le B\e^{\tau|s|}$ for every $s\in\R$.}
For $x\in\Dom(A)\cap\Ran(A)$, \eqref{bip:rho} and
$\cosh(\sigma s)\ge\tfrac12\e^{\sigma|s|}$ give
\[
 \int_0^\infty\|\rho_\sigma(tA)x\|^2\dt
 \le 2\sigma B^2\|x\|^2\int_\R\e^{-2(\sigma-\tau)|s|}\dd s
 =\frac{2\sigma B^2}{\sigma-\tau}\|x\|^2.
\]
To extend the estimate to $X$, take a sequence from $\Dom(A)\cap\Ran(A)$ tending to $x$.
For each fixed $t>0$, $\rho_\sigma(tA)$ is bounded, so Fatou's
lemma gives the same estimate at $x$. Finally $A^*$ satisfies the
standing hypotheses, with
$(A^*)^{\ii s}=(A^{-\ii s})^*$ and
$\rho_\sigma(tA^*)=\rho_\sigma(tA)^*$. Conjugating the contour formula gives the identity for
$\rho_\sigma$ and gives $\eta(A^*)=\eta(A)^*$. To see the power
identity, take adjoints in
$A^{-\ii s}\eta(A)=[z\mapsto z^{-\ii s}\eta(z)](A)$.
This gives
\[
  \eta(A^*)(A^{-\ii s})^*=[z\mapsto z^{\ii s}\eta(z)](A^*).
\]
The graph equation \eqref{regular} for $A^*$ now gives the identity
on $X$. Since the same exponential bound holds for $(A^*)^{\ii s}$,
applying the square function estimate just proved to $A^*$ proves the second inequality
in \eqref{upper}.
\end{proof}

The implication from the paired square estimates to bounded
calculus is part of McIntosh's Hilbert space theorem \cite{McI};
see also \cite[Theorem~2.1]{KW}.
The qualitative equivalence between bounded imaginary powers and
bounded holomorphic calculus on Hilbert space, including equality
of the optimal angles, is part of the standard theory
\cite[Theorem~15.3.23]{HNVW3}.

\begin{remark}[Square functions on a Banach space]
The implication from the paired estimates to the weak
estimate has a Banach space version. Here one uses a square function
estimate and a dual square function estimate in the sense of Haak and
Haase. Put $H=L^2((0,\infty),\mathrm dt/t)$, and let
$\gamma(H;X)$ denote the space of $\gamma$-radonifying operators from
$H$ to $X$. To apply their factorisation, fix
$\omega(A)<\theta<\sigma$. Squaring the pointwise estimate for
$\rho_\sigma$ and substituting $r=t|z|$ gives
\[
 \sup_{z\in\Sigma_\theta}\int_0^\infty|\rho_\sigma(tz)|^2\dt
 \le \frac{q}{\cos^2(q\theta/2)}
       \int_0^\infty\min(r^q,r^{-q})\,\frac{\mathrm dr}{r}
 =\frac{2}{\cos^2(q\theta/2)}.
\]
Thus $z\mapsto[t\mapsto\rho_\sigma(tz)]$ takes bounded values in $H$.
Pairing this function with a bounded $h\in H$ of compact support
gives a holomorphic scalar function by integration over a compact
scale interval. The uniform $H$-bound and density give the same
conclusion for every $h\in H$, so the symbol is holomorphic as an
$H$-valued function.

The first estimate says that the square function associated
with $\rho_\sigma$ defines a bounded map $S:X\to\gamma(H;X)$, with
$\|S\|\le M$. On bounded functions $h$ supported in a compact
subinterval of $(0,\infty)$ it is given by
\[
 (Sx)h=\int_0^\infty h(t)\rho_\sigma(tA)x\dt .
\]
The second estimate concerns the dual square function $S_*$ for the
same kernel. Its range space is the trace dual
$\gamma'(H^*;X^*)=\gamma(H;X)^*$, where the identification is by the
trace pairing. For the present $L^2$-space we identify $H$ with $H^*$
by the bilinear pairing
\[
 h\mapsto\Big[k\mapsto\int_0^\infty h(t)k(t)\dt\Big].
\]
With this convention the estimate reads
$\|S_*x^*\|_{\gamma'(H;X^*)}\le M_*\|x^*\|$ for $x^*\in X^*$.
The Banach adjoint $S_*^*$ maps $\gamma(H;X)^{**}$ into $X^{**}$.
By \cite[Theorem~2.13]{HH}, it maps the canonical copy of
$\gamma(H;X)$ into the canonical copy of $X$. Its restriction
therefore defines an operator $T:\gamma(H;X)\to X$ with
$\|T\|\le M_*$. The scalar factorisation of Haak and Haase
\cite[Theorem~3.12 and Corollary~3.13]{HH}, applied with
coefficient $\mathbf1_{(a,b)}w$, now gives
\[
 \int_a^b w(t)\psi_\sigma(tA)x\dt
    =T\big((Sx)M_{\mathbf1_{(a,b)}w}\big),
\]
where $M_{\mathbf1_{(a,b)}w}$ is multiplication on $H$.
By the ideal property of $\gamma(H;X)$ we have
\[
 \big\|T\big((Sx)M_{\mathbf1_{(a,b)}w}\big)\big\|
 \le \|T\|\,\|Sx\|_{\gamma(H;X)}\,
        \|M_{\mathbf1_{(a,b)}w}\|
 \le MM_*\|x\|\,\|w\|_\infty .
\]
Taking the suprema in \eqref{weakconstant} gives
$C_{\psi_\sigma}(A)\le MM_*$. Consequently $MM_*$
also bounds the $H^\infty(\Sigma_\sigma)$-calculus, and
Theorem~\ref{bip:angle} gives \eqref{bip:sinh} with this constant.
\end{remark}

\appendix

\section{Comparison with Mellin inversion}\label{sec:mellin-inversion}

Let $\omega(A)<\theta<\pi$ and $\psi\in H^1(\Sigma_\theta)$.
Suppose that $w$ is bounded and integrable with respect to $\mathrm dt/t$.
To compare the weighted Calder\'on integral for $m=\Spsi w$ with Mellin
inversion, we first compute the Mellin transform of $m$. For a function
$p$ integrable with respect to $\mathrm dr/r$ we use the convention
\[
 (\mathcal M p)(s)=\int_0^\infty r^{-\ii s}p(r)\,\frac{\mathrm dr}{r}
 \qquad(s\in\R).
\]
Thus $c_p(s)=(\mathcal M p)(-s)$ for the kernels in \eqref{mellin}.
The substitution $r=\e^v$ identifies $(\mathcal M p)(s)$ with the
Fourier transform of $v\mapsto p(\e^v)$ at $s$.

First, $m$ belongs to $H^1(\Sigma_\theta)$. Indeed, on
each ray of argument $\sigma\in(-\theta,\theta)$, Fubini's theorem gives
\[
 \int_0^\infty\int_0^\infty |w(t)\psi(tr\e^{\ii \sigma})|
           \dt\,\frac{\mathrm dr}{r}
 \le \Bigl(\int_0^\infty |w(t)|\dt\Bigr)\|\psi\|_{H^1(\Sigma_\theta)}.
\]
Here the inner radial integral after interchange is independent of
$t$, by dilation invariance. Taking $\sigma=0$ justifies the use of Fubini's theorem in the
Mellin transform of $m$.

With $u=tr$ we obtain
\[
 (\mathcal Mm)(s)=(\mathcal M\psi)(s)(\mathcal Mw)(-s).
\]
The sign in the second factor follows from $r^{-\ii s}=u^{-\ii s}t^{\ii s}$.

The classical inverse formula integrates the imaginary powers of $A$
against the Mellin transform of the spectral symbol. It is recorded,
for example, in the introduction to Kriegler and Weis
\cite{KrW}. We verify its agreement with the
sectorial calculus under a convenient sufficient hypothesis. Suppose
that the imaginary powers $A^{\ii s}=[z\mapsto z^{\ii s}](A)$
are bounded on $X$ for every $s\in\R$ and that
$\|A^{\ii s}\|\le M\e^{\tau|s|}$ for some $0\le\tau<\theta$.
These powers form a strongly continuous group
\cite[Proposition~15.3.5]{HNVW3}. For every $F\in H^1(\Sigma_\theta)$,
\begin{equation}\label{eq:mellin-inversion}
 F(A)x=\frac{1}{2\pi}\int_\R (\mathcal MF)(s)A^{\ii s}x\dd s
 \qquad(x\in X),
\end{equation}
where the integral converges absolutely in $X$.

To prove this, choose $\max\{\omega(A),\tau\}<\delta<\nu<\theta$.
In the logarithmic variable we may move the contour for
$(\mathcal MF)(s)$ from the real axis to the line of imaginary part
$-\nu\operatorname{sgn}(s)$. For fixed $s$, the integral over a
vertical side with real part $v$ satisfies
\[
 \Bigl|\int_v^{v-\ii\nu\operatorname{sgn}(s)}
       F(\e^\xi)\e^{-\ii s\xi}\dd\xi\Bigr|
 \le \nu\sup_{|y|\le\nu}|F(\e^{v+\ii y})|
 \to 0 \ \ \hbox{as} \ |v|\to\infty
\]
by Lemma~\ref{interior}. On the shifted line the exponential has
modulus $\e^{-\nu|s|}$, so
\[
 |(\mathcal MF)(s)|\le\|F\|_{H^1(\Sigma_\theta)}\e^{-\nu|s|}.
\]
In particular,
\[
 \int_\R |(\mathcal M F)(s)|\,\|A^{\ii s}x\|\dd s
 \le M\|F\|_{H^1(\Sigma_\theta)}\|x\|\int_\R\e^{-(\nu-\tau)|s|}\dd s
 =\frac{2M}{\nu-\tau}\|F\|_{H^1(\Sigma_\theta)}\|x\|.
\]
Fourier inversion for the continuous integrable function $v\mapsto F(\e^v)$
gives $F(r)=(2\pi)^{-1}\int_\R(\mathcal MF)(s)r^{\ii s}\dd s$ for
$r>0$. The integral defines a holomorphic function on $\Sigma_\nu$
by locally uniform convergence, so the identity extends to that sector.

For $z$ on the contour $|\arg z|=\delta$ we have
$|z^{\ii s}|\le\e^{\delta|s|}$. Inserting the scalar identity in
the contour formula for $(\eta F)(A)$ therefore gives
\[
 (\eta F)(A)x=\frac{1}{2\pi}\int_\R
  (\mathcal MF)(s)[z\mapsto\eta(z)z^{\ii s}](A)x\dd s .
\]
Indeed, on $\partial\Sigma_\delta$ the integrand satisfies
\[
 \big\|(\mathcal MF)(s)\,\eta(z)z^{\ii s}R(z,A)x\big\|
 \le M_\delta\|F\|_{H^1(\Sigma_\theta)}\|x\|\,
      \frac{|\eta(z)|}{|z|}\,\e^{-(\nu-\delta)|s|}.
\]
The right-hand side is integrable with respect to $|\mathrm dz|\,\mathrm ds$,
so Fubini's theorem applies. The product rule identifies the operator
inside the integral with $\eta(A)A^{\ii s}$, and the left-hand side is
$\eta(A)F(A)x$. Taking $\eta(A)$ outside the integral and using its
injectivity proves \eqref{eq:mellin-inversion}.

In particular, for the integrable bounded weights considered above,
the coefficient of $A^{\ii s}$ in the Mellin representation of $m(A)$
is $(\mathcal M\psi)(s)(\mathcal Mw)(-s)/(2\pi)$. The  weighted Calder\'on
representation gives the same operator directly. For
$\omega(A)<\delta<\theta$, \eqref{cauchy2} and dilation invariance give
\[
 \int_0^\infty |w(t)|\,\|\psi(tA)\|\dt
 \le \frac{M_\delta}{\pi}\|\psi\|_{H^1(\Sigma_\theta)}
       \int_0^\infty|w(t)|\dt<\infty .
\]
Thus the weighted Calder\'on integral converges absolutely in
operator norm. On each finite interval its truncation is $m_{a,b}(A)$ by
Proposition~\ref{basic}. Applying Corollary~\ref{basic-convergence}\textup{(ii)}
along any exhausting sequence now gives $x\in\D(m(A))$ and identifies the
limit at $x$ with $m(A)x$, for every $x\in X$. This last argument uses
only the standing sectorial hypotheses on $A$.

\section*{AI Disclosure Statement}
The author used ChatGPT (OpenAI) to explore examples, develop and
check proof arguments, and revise the exposition. The author takes
full responsibility for the mathematical results and their presentation.

\end{document}